\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.22in,textheight=8.95in,centering,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Prescribing Algebraic Stable Commutator Length in Torsion-Free Word-Hyperbolic Groups},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Algebraic values, optimal commutator length and accumulation in hyperbolic groups},
  pdfkeywords={stable commutator length, hyperbolic groups, substitutions, quasimorphisms}
}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\scl}{scl}
\DeclareMathOperator{\Def}{def}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\BH}{B_1^H}
\newcommand{\one}{\mathbf{1}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\reserveheight}[1]{%
  \par\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi}
\title{Prescribing Algebraic Stable Commutator Length\\
in Torsion-Free Word-Hyperbolic Groups}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle
\vspace{-0.7\baselineskip}

\begin{abstract}
Every positive real algebraic number $s$ occurs as $\scl_G(z)$
for a generator $z\in[G,G]$ of a two-generator torsion-free
word-hyperbolic group, disproving Calegari's rationality conjecture.
We attain the minimum $\cl_G(z)=\lceil s+1/2\rceil$ and bound
$\cl_G(z^m)-ms$ uniformly for $m\ge1$. On a section of the unit
ball of twice stable commutator length, a rational hyperplane
exposes the frequency vector of a substitution. Two integral
weights per letter convert this vector into the value $s$.
For $s\ge3/4$ the same group can also realize distinct values
tending to $s$ from below.
\end{abstract}

\section{The spectrum and the prescription problem}

Calegari proved that stable commutator length is rational in free
groups \cite{free} and conjectured the same for elements of the
commutator subgroup of every word-hyperbolic group
\cite[Problem~18.40, p.~131]{kourovka}. In the examples below,
the obstruction to rationality comes from cutting a filling along
attaching circles. The least cost per unit of boundary degree can
force the normalized degrees on those circles to converge to an
irrational vector. Conjugation produces fillings approaching this
limit. Recognizing blocks in the boundary words gives the lower bound.

For $g\in[G,G]$ let $\cl_G(g)$ be the least number of commutators
$[x,y]=xyx^{-1}y^{-1}$ with product $g$. By subadditivity,
$\scl_G(g)=\lim_{m\to\infty}\cl_G(g^m)/m=\inf_{m\ge1}\cl_G(g^m)/m$.

\begin{theorem}[Algebraic prescription]\label{thm:main}
For every real algebraic $s>0$, put $e=[\Q(s):\Q]$.
There is a torsion-free word-hyperbolic group $G$ presented on two
generators $z,x$ with $e+1$ relators. The generator $z$ has infinite
order, lies in $[G,G]$ and satisfies
\begin{equation}\label{eq:target}
       \scl_G(z)=s,\qquad \cl_G(z)=\lceil s+1/2\rceil .
\end{equation}
The number of generators and the commutator length are both minimal
among all groups realizing $s$. Moreover, for every $m\ge1$,
\begin{equation}\label{eq:rate}
  \lceil ms+1/2\rceil \le \cl_G(z^m) \le ms+C_s
\end{equation}
with an effective constant for the chosen construction. The exponents
attaining the lower bound have bounded gaps. For irrational $s$
the construction can be chosen so that the exponents missing this
bound also have bounded gaps.
If $z$ may be given by a word, $e$ relators suffice on two generators,
with the same length bounds. Any finite list of nonnegative real
algebraic numbers can be realized simultaneously on elements of the
commutator subgroup of one two-generator torsion-free word-hyperbolic
group, with optimal commutator lengths and the same power estimates
for its positive entries. Zero is realized by the identity. For a
list, the sum of the degrees of its distinct positive entries suffices
for the number of relators when the elements are given by words.
\end{theorem}

In particular every positive real algebraic number at most $1/2$
occurs on a single commutator. For $d=\max\{2,e\}$ the geometry is
most apparent in a presentation on $3d+4$ generators with $2d+1$
relators. Passing to two generators preserves the commutator length
of every power. The homology calculation just after the proof of
Theorem~\ref{thm:main} in Section~\ref{sec:two} shows that the two
relator counts for a single target are minimal for the respective
groups constructed there. We put no bound on relator lengths.

The group in this prescription can vary with the number. How much
of the spectrum can one retain in a single group?

\begin{theorem}[Accumulation in a fixed group]\label{thm:acc}
For each real algebraic $s\ge0$ there is a two-generator torsion-free
word-hyperbolic group $J$ whose commutator subgroup realizes every
stable commutator length
\[
 s+\sum_{i=1}^k\left(1-\frac1{2n_i}-\frac1{2m_i}\right)
 \qquad(k\ge0,\ n_i,m_i\ge2\text{ integers}).
\]
For $s=0$ one can take $J=F_2$. For $s>0$ one can take $J$ with
$[\Q(s):\Q]$ relators. In particular the values include
\[
       s+\frac34-\frac1{2m}\quad(m\ge2),\qquad s+\frac34 ,
\]
as well as
\begin{equation}\label{eq:acc}
       s+\frac52-\frac1n\quad(n\ge3),\qquad s+\frac52 .
\end{equation}
For positive $s$ the same values occur in $G*F_2$ and $G*F_4$
with $G$ as in Theorem~\ref{thm:main}. Furthermore, for every real
algebraic $\xi\ge3/4$ one can realize $\xi$ on a generator of
commutator length $\lceil\xi+1/2\rceil$ and all $\xi-1/(2m)$, $m\ge2$,
on elements of the derived group of the same two-generator torsion-free
word-hyperbolic group. Here $2[\Q(\xi):\Q]+1$ relators suffice
for $\xi>3/4$ and two suffice for $\xi=3/4$.
\end{theorem}

Taking $s=\xi-3/4$ gives a strictly increasing sequence with limit
$\xi$, all in the field $\Q(\xi)$. In fact each term generates this
field. The dependence of the group on the base value is essential.
By the gap theorem of Calegari and Fujiwara \cite[Theorem~A]{gap},
in a fixed word-hyperbolic group every element of the derived group
either has stable length bounded below by a positive constant
depending only on the group
or has a power conjugate to its inverse. In the latter case the stable
length is zero, since $aga^{-1}=g^{-1}$ implies $g^{2m}=[g^m,a]$.

\subsection{How the two weights enter}

A surface over a group is a compact oriented surface mapped to a connected
space with that fundamental group. Boundary words are read up to oriented
free homotopy. The surface relation identifies $\cl_G(g)\le p$ with the
existence of a connected genus-$p$ filling with one boundary reading $g$.
With several boundaries the relation uses a product of conjugates of
their labels. We measure cost by negative Euler characteristic on
surfaces without disks or spheres.

Consider the elementary identity
\[
  (az^2)\bigl(z^{-2}(bz^3)z^2\bigr)z^{-5}=ab .
\]
The conjugating power of $z$ records the weight already read.
The two mixed boundaries contribute $2$ and $3$ to the degree of
the remaining boundary, while the word to be filled is just $ab$.
In general put $U_i=a_i z^{k_i}$ and attach a surface of genus
$h_i$ along $U_i$. A letter contributes $k_i$ to the exterior
degree, $2h_i-1$ to the cost of the attached surface and one more
unit of cost for the arc separating the letter from the power of $z$.
Thus for a positive word with count column $u$ the degree is $ku$
and these costs sum to $2hu$, where $k,h$ are positive integer rows.

To make the cost of filling the word itself negligible, start with
a fixed power $a_1^{m_0}$ that vanishes in integral homology in an
ascending extension $H$. The substitution $\phi$ acts there by
conjugation by the stable letter $t$.
All iterates of this power therefore bound surfaces of the same
genus, although their lengths grow and their letter frequencies
converge to a vector $v$. The resulting stable length is at most
$hv/(kv)$.

Why can no other surface do better? Its attaching circles can run
in either direction and their letters can occur in any order.
Moreover, iterating the substitution erases even the discrepancy
in the letter counts before normalization. The blocks in a deep
iterate can nevertheless be recognized. This lets a quasimorphism
detect the discrepancy of the original word. A single large iterate
of $a_1^{m_0}$ then supplies enough positive circles to absorb all
negative multiplicities at bounded extra cost.

In the language of chains, the functional $u\mapsto\one u$ exposes
$v$ on the unit ball of
\[
 u\longmapsto 2\scl_K\left(\sum_i u_i U_i-(ku)z\right),
 \qquad K=H*\langle z\rangle ,
\]
where $\one$ is the row of ones and $H$ is the ascending extension
implementing the substitution. The cost grows at least linearly
with distance from the frequency line. We may therefore tilt the
supporting hyperplane slightly and keep the same point of contact.
The rows in \eqref{eq:rows} exploit this freedom. One matrix selects
the line, while a commuting matrix acts on it by $s$. This gives
$(h-sk)v=0$ with integral $h,k$, even when $s$ has a conjugate
of larger modulus.

The large iterates alone give fillings at widely separated degrees.
For intermediate powers take a prefix $w$ of the infinite fixed word.
Then $\phi(w)=wy$ and $y=w^{-1}twt^{-1}$ is a single commutator.
As the prefix grows one letter at a time, the exterior degrees for
these genus-one fillings increase in bounded steps.

Two further operations on surfaces serve different purposes.
Cutting along a new generator in Proposition~\ref{prop:two} recovers
a filling over the old group with the same boundary list and no
greater genus in the one-boundary case. Closing the last boundary
in Section~\ref{sec:closed} turns signed degrees into homology
coordinates. Maximizing one integral functional on the simplicial
unit ball then gives the dual norm in Corollary~\ref{cor:cohom}.

\subsection{Relation to other realization results}

Zhuang \cite{zhuang} and Fournier-Facio and Lodha \cite{ffl} obtained
irrational values in finitely presented groups using lifts of circle
actions. The infinite central translation in these groups precludes
nonelementary word hyperbolicity. Theorem~\ref{thm:main} covers all
nonnegative real algebraic integers, answering the realization
question in \cite[Question~6.11]{ffl} in this range. Heuer \cite[Theorem~A]{heuer} obtained
the nonnegative right-computable spectrum for recursively presented
groups. Blanchi's embedding theorem and its corollary
\cite[Theorem~A and Corollary~A]{blanchi} give this entire spectrum
in one finitely presented group. The gap theorem rules out a
word-hyperbolic group with this spectrum. Khrulev \cite[Theorem~1.1 and Section~3]{khrulev}
obtains an irrational value in a right-angled Artin group on
$111$ vertices. Its defining graph has a clique of size fifteen,
hence the group contains $\Z^{15}$. Our construction uses a single
stable letter to implement all depths of substitution.

For a graph of groups the formula of Chen and Heuer
\cite[Theorem~4.2]{ch} expresses the cost of a sum of vertex chains as
an infimum over adjustments by edge chains. Our element fixes a vertex,
and the signed degrees on the attaching circles are precisely the
variables in such an adjustment. The key issue is how the vertex cost
changes near its minimum. Chen's rationality theorem
\cite[Theorem~5.11]{chen} assumes vanishing
vertex stable commutator length and central, mutually commensurable
incident edge images. The free surface groups here already have
noncentral boundary words of positive stable commutator length.
We will also detect a positive value in the central group.

Cummins and Ivanov \cite[Theorem~1.1]{ci} embed a countable group
in a two-generator group preserving solvability of quadratic equations
up to a prescribed bound on the number of variable occurrences.
Blanchi \cite[Section~7.1]{blanchitwo} uses two-generator groups
and periodic models in an embedding construction preserving stable
commutator length. For oriented surfaces we need the least genus
for each boundary word, with no bound on that genus.
Proposition~\ref{prop:two} preserves the minimum cost for any list
of nontrivial boundary labels with zero sum in integral homology.
The ambient group remains hyperbolic if the original group was.

\section{A quasimorphism controlling all positive words}\label{sec:words}

\subsection{Substitution data}

Fix $d\ge2$ and a substitution $\phi$ sending each generator of
$F=F(a_1,\ldots,a_d)$ to a positive word. Write $c(w)$ for the column
of counts in a positive word, $M e_i=c(\phi(a_i))$ for the incidence
matrix and $\one$ for the row of ones. Let $L$ and $m_*$ be the longest
and shortest image lengths. Use the induced matrix $1$-norm, the maximum
absolute column sum. We impose three conditions.
\begin{enumerate}
\item All entries of $M$ are positive. Each image begins and ends with
the letter it replaces. For some integer $w_0\ge2$, all length-$w_0$
windows internal to the images are distinct, counting both image and
offset. Also $3w_0\le m_*$ and $L<2m_*$.
\item The symmetrized relators
$R_i=t a_i t^{-1}\phi(a_i)^{-1}$ satisfy $C'(1/6)$.
\item There is a rank-one projection $P$ with strictly positive entries
such that
\[
  M=\mu P+B,\qquad \mu>1,\qquad PB=BP=0,\qquad \norm B_1\le 1/2 .
\]
\end{enumerate}
Let $v$ span the image of $P$ with $\one v=1$. Set
\[
        D=I-v\one,\qquad C=2(4L+2).
\]
Thus $Du=u-v(\one u)$ measures discrepancy from the prescribed
frequencies. We have $DP=0$, $\norm D_1\le2$ and $DM^j=DB^j$ for
$j\ge0$. In general $D$ and $I-P$ are different projections.
For a scalar row $r$, the operator norm from $\ell^1$ to $\R$
is $\norm r_\infty=\max_i|r_i|$. In particular
$|ru|\le\norm r_\infty\norm u_1$ and
$\norm{rM}_\infty\le\norm r_\infty\norm M_1$.

Let $H=\langle F,t\mid R_i=1,\ 1\le i\le d\rangle$. The endpoint
condition on signed letters prevents cancellation at reduced junctions,
so $\phi$ is injective. With $\iota_j(x)=\iota_{j+1}(\phi(x))$ the stage
maps of the direct limit $F_\infty$, we have
\[
 H=F_\infty\rtimes\langle t\rangle,\qquad
 t\iota_j(x)t^{-1}=\iota_j(\phi(x)).
\]
The inverse action advances the stage. The maps
$\iota_j(x)\mapsto t^{-j}xt^j$ and $x\mapsto\iota_0(x)$ for $x\in F$,
both fixing $t$, give inverse isomorphisms. Thus $F$ embeds. A torsion
element projects trivially to $\Z$ and lies in a free stage. This proves
torsion-freeness. The finite small-cancellation presentation gives a
linear isoperimetric inequality by the Dehn algorithm
\cite[Chapter~V]{ls}, so $H$ is word-hyperbolic.

\subsection{Recovering discrepancy before substitution}

The discrepancy of an iterate tends to zero, yet a homogeneous
quasimorphism on $H$ takes the same value on every iterate of a word.
We need a count on arbitrarily deep iterates which remembers the original
discrepancy. We allow a linear map $W$ into any finite-dimensional normed
space satisfying
\begin{equation}\label{eq:W}
        \norm{WM^j u}\le 2\cdot 2^{-j}\norm u_1
        \quad (j\ge0,\ u\in\R^d).
\end{equation}
We will use both $W=D$ with the $1$-norm and scalar tests annihilating
the frequency line.

\begin{lemma}\label{lem:score}
There is a homogeneous quasimorphism $Q$ on $H$ of defect at most two
such that, simultaneously for every $W$ satisfying \eqref{eq:W},
\begin{equation}\label{eq:q}
         Q(w)\ge \frac{\norm{Wc(w)}}{4L+2}
         \qquad\text{for every positive word }w .
\end{equation}
\end{lemma}

\begin{proof}
Call a word \emph{legal} if it occurs as a contiguous factor in some
$\phi^j(a_i)$, $j\ge0$. Include the empty word. For every legal $u$,
\[
                       \norm{Wc(u)}\le4L .
\]
At level $r$ measure a word $p$ by $\norm{WM^r c(p)}$.
For a prefix or suffix of an image, of length $l$, measure either $p$
itself or the full image minus its complement. By \eqref{eq:W} the
better bound is
\[
   2\cdot2^{-r}\min\{l,L-l+1/2\}\le 2^{-r}L ,
\]
where the last inequality uses integrality of $l$ and $L$.
Starting at $r=0$,
remove the two partial end blocks and continue on the consecutive
factor one level earlier, increasing $r$ by one. If the factor lies
in one block, charge it in full and stop. In either case the cost at
level $r$ is at most $2L\,2^{-r}$, also for the last unexpanded
letter. Sum over $r\ge0$.

We also have reverse recognition
\[
                    \phi(u)\text{ legal}\ \Longrightarrow\
                    u\text{ legal}.
\]
A complete image occurring in a concatenation of images meets at most
three blocks, since four would require at least $2m_*+2$ letters.
It overlaps one block in at least $w_0$ consecutive letters. This
internal window determines both the block type and the offset. Thus the
whole image aligns. Applying this to every block of a nonempty $\phi(u)$
recovers $u$ at the preceding level. No assumption on windows across a
junction is needed.

Let $p(w)$ be the fewest nonempty legal factors in a partition of $w$,
with $p(1)=0$. Splitting at a junction cuts at most one factor, and
partitions concatenate. Hence
\begin{equation}\label{eq:join}
          p(x)+p(y)-1\le p(xy)\le p(x)+p(y).
\end{equation}
Images of legal factors are legal. The integers $p(\phi^m(w))$ decrease
weakly to a limit $\ell(w)$, invariant under $\phi$ and satisfying
\eqref{eq:join} in place of $p$.

Partition $\phi^m(w)$ into $b$ legal factors for $w\ne1$. Mark a letter
of $w$ when a cut falls strictly inside its depth-$m$ image. At most
$b-1$ letters are marked, even if several cuts meet the same image.
Within each factor the whole unmarked images form a consecutive
$\phi^m(u)$, possibly empty. Reverse recognition gives a legal $u$.
Each of the $b$ unmarked strings thus costs at most $4L$ in the
original word. By \eqref{eq:W} at $j=0$ each marked letter costs
at most two, so the total is at most $4Lb+2(b-1)$. Taking the
minimum and passing to the limit gives
\[
                    \norm{Wc(w)}\le (4L+2)\ell(w).
\]

On a reduced word give each maximal positive run $x$ the score
$\ell(x)-1/2$ and each maximal negative run $x^{-1}$ its negative.
Let $f$ be the sum. It is antisymmetric and substitution invariant,
since no reduced junction cancels under substitution. Centering the
score makes each reduced junction cost at most $1/2$ by
\eqref{eq:join}, and only like signs incur a cost.

In a product $(xc)(c^{-1}y)$ take $c$ to be the full cancellation
segment. The scores of $c$ and $c^{-1}$ cancel. Of the three reduced
junctions $x\mid c$, $c^{-1}\mid y$ and $x\mid y$, at most two merge
runs. Indeed, if the first two do, $x$ ends and $y$ begins with opposite
signs. Empty segments incur no junction cost. Thus
$\Def(f):=\sup_{u,v}|f(uv)-f(u)-f(v)|\le1$.

The function $f_\infty(\iota_j(x))=f(x)$ is well defined and invariant
under $t$. Evaluation at a common stage and the semidirect product
rule give an antisymmetric function $F_H(xt^j)=f_\infty(x)$ of defect
at most one. Put $Q(y)=\lim_{n\to\infty}F_H(y^n)/n$. Subadditivity of
$F_H(y^n)+1$ and $|F_H(y^n)-nF_H(y)|\le n-1$ give existence and
$|Q-F_H|\le1$. Subsequences and antisymmetry give homogeneity for
integer powers. Evaluating on conjugates of $y^n$ and dividing by $n$
gives conjugacy invariance.

Write $(xy)^n$ as $x^n$ followed by $n$ conjugates of $y$. Evaluating
$F_H$ costs at most $n$ in junction errors, and replacing its values
on the conjugates by $Q(y)$ costs at most another $n$. Division by
$n$ gives $\Def(Q)\le2$ in the limit. Finally, for nonempty positive
$w$ we have $F_H(w^n)=\ell(w^n)-1/2$ and $c(w^n)=nc(w)$, proving
\eqref{eq:q}. The empty word gives equality.
\end{proof}

For a surface $S$ over $H$ without disk or sphere components,
\begin{equation}\label{eq:pants}
   \left|\sum_{\gamma\subset\partial S} Q(\gamma)\right|
                        \le 2(-\chi(S)).
\end{equation}
On a pair of pants the three oriented boundaries have representatives
with product one. Apply the defect bound, then cancel the terms on
internal circles by conjugacy invariance and antisymmetry. Annuli and
tori contribute zero. For an annulus the two summands can be individually
nonzero, so the placement of the absolute value matters. If the
boundaries are positive words of total count column $u$, their scores
are nonnegative. Summing \eqref{eq:q} and using the triangle inequality
gives
\begin{equation}\label{eq:positive}
                     -\chi(S)\ge \norm{Wu}/C .
\end{equation}
This estimate is independent of the order of the letters. Cutting a
filling along an attaching circle can, however, give the opposite
orientation on a whole boundary. We need an estimate in terms of
signed totals before the letters can be treated as positive words.

\section{A signed surface inequality}\label{sec:central}

Fix positive integers $k_i$, put $K=H*\langle z\rangle$ with $z$ of
infinite order, and write $U_i=a_i z^{k_i}$. Consider a possibly
disconnected surface $T$ over $K$ without disk or sphere components.
Allow arbitrary nonzero powers of $U_i$ and $z$ on its boundaries.
Let $u_i$ be the signed exponent total in $U_i$ and $-n$ the total in
the pure $z$ labels. Projection onto $\langle z\rangle$ gives $n=ku$.

\begin{proposition}\label{prop:central}
For every such $T$ and every $W$ as in \eqref{eq:W},
\begin{equation}\label{eq:central}
                -\chi(T)\ge \one u+\norm{Wu}/C .
\end{equation}
There are connected surfaces $T_j$ of fixed genus $p_0$ with positive
unit mixed boundaries of count column $u_j=m_0 M^j e_1$ and a single
boundary $z^{-ku_j}$, for some $m_0>0$. Every coordinate of $u_j$
tends to infinity and $\norm{Wu_j}\to0$.
\end{proposition}

We prove the estimate first for $u\ge0$ coordinatewise. Then one
comparison surface will absorb all the negative entries of arbitrarily
many copies of $T$ at a bounded extra cost.

\subsection{Equalizing boundary degrees}\label{sec:normalize}

Suppose $u\ge0$. If $u=0$ the estimate is immediate. Otherwise some
individual exponents can still have the wrong sign. For instance, two
circles of exponents $2$ and $-3$ cannot be glued directly. A six-sheeted
cover can give two lifts of exponent $6$ and three of exponent $-6$.
To obtain compatible covers of the entire surface for unequal $k_i$,
we equalize absolute degrees \emph{after projection}.

Discard closed components. At each of the following steps use the same
total covering degree on every remaining component.
\begin{enumerate}
\item Choose a prime $p$ larger than two and every boundary count.
On a planar component with $b\ge3$ boundaries take the cyclic cover
given by boundary residues $1,\ldots,1,1-b$ modulo $p$. They sum to
zero and are all nonzero. Each boundary has one lift and the cover is
connected of genus $(p-1)(b-2)/2>0$. Take $p$ copies of every other
component.
\item On each positive-genus component use the connected double cover
given by sending one handle generator to $1$ modulo two and all other
generators to zero. The two lifts of each boundary agree in label and
degree and lie on the same component. Use two copies of each annulus.
\item For a boundary of current exponent $e$ in a label of weight $k_i$
take $q=|e|k_i$, using weight one for $z$. Choose $J$ divisible by
all these $q$. Assign opposite residues $q,-q$ modulo $J$ to each
boundary pair on the positive-genus components. On an annulus the two
values of $q$ agree by projection, so use opposite residues there too.
These assignments sum to zero on each component and extend by zero on
the handles. The translation action on $\Z/J$ defines a possibly
disconnected cover. There are $q$ cycles of length $J/q$, so each
lifted exponent is $\operatorname{sgn}(e)J/k_i$.
\end{enumerate}
Both signed totals and Euler characteristic have scaled by $2pJ$.
Now glue opposite powers of each label by annuli until no such pair
remains. This preserves both quantities and creates no component of
positive Euler characteristic. Discarding closed components can only
lower the cost. The remaining mixed powers are positive, the pure
powers negative, and labels of total zero disappear. By homogeneity it
suffices to prove \eqref{eq:central} with the current totals.

\subsection{The contribution of the arcs}\label{sec:cut}

Join a space for $H$ to a circle for $z$ by an interval. Read each mixed
syllable $a_i z^{k_i}$ by crossing the interval twice, and put pure
boundaries on the circle. By transversality the inverse image of the
midpoint consists of $\one u$ proper arcs and possibly circles. There
are two endpoints per mixed syllable, irrespective of its weight.

Compress each circle, which maps to a point. Cutting a circle with
null-homotopic image and capping both cuts increases $\chi$ by two.
At most one sphere can result in a step starting without closed
components. Discard it and any other closed components. No disk retaining
an original boundary can occur by nonzero projection. These operations
never increase the cost. The caps can be pushed to the respective sides
of the midpoint.

Cut the arcs and contract the half intervals to obtain $S_H$ and $S_z$.
Each boundary meeting a cut follows an original segment between successive
endpoints. On the $H$ side the segments give nonempty positive words of
aggregate counts $u$. On the circle side each boundary is either an
uncut pure circle or a nonempty positive concatenation of the powers
$z^{k_i}$. The embedding of $F$ and the nonzero winding numbers exclude
disks on the respective sides. Cutting the arcs raises $\chi$ by $\one u$,
so \eqref{eq:positive} gives
\[
 -\chi(T)\ge \one u-\chi(S_H)-\chi(S_z)\ge\one u+\norm{Wu}/C .
\]

\subsection{Comparison surfaces and unrestricted signs}\label{sec:comparison}

The matrix $I-M$ is invertible. On $\operatorname{im}P$ it acts by
$1-\mu$, and on $\ker P$ by $I-B$. Clearing denominators gives
$(I-M)b=m_0e_1$ with $m_0$ a positive integer and $b$ integral.
The exponent columns of the relators $R_i$ in the letter coordinates
are those of $I-M$, and the $t$ exponents vanish. Thus
$a_1^{m_0}\prod_i R_i^{-b_i}$ is balanced. A balanced word of length
$2p$ is a product of at most $p$ commutators. Remove its first signed
letter $x$ and a matching inverse by writing
$xVx^{-1}Y=[x,V]VY$ and repeat. This gives an effective
$p_0\ge1$ with $\cl_H(a_1^{m_0})\le p_0$.
For a filling of $(a_1^{m_0})^n$ the boundary has score at least
$n m_0\norm{De_1}_1/(4L+2)$ by \eqref{eq:q}. Applying
\eqref{eq:pants} and dividing by $2n$ gives
$\scl_H(a_1^{m_0})\ge m_0\norm{De_1}_1/(2C)>0$, since $De_1\ne0$.
Inclusion and retraction give the same value in $K$.

Write $\phi^j(a_1)^{m_0}=y_1\cdots y_b$ with $b=\one u_j$,
$u_j=m_0M^j e_1$. Put $s_0=0$, $s_i=\sum_{\nu=1}^i k(y_\nu)$ for
the running weight and $n_j=s_b=ku_j$. Cancellation gives
\begin{equation}\label{eq:telescope}
 \left(\prod_{i=1}^b z^{-s_{i-1}}(y_i z^{k(y_i)})z^{s_{i-1}}\right)
 z^{-n_j}=y_1\cdots y_b .
\end{equation}
Indeed the partial product ends in $z^{s_i}$. The right side is conjugate
by $t^j$ to $a_1^{m_0}$. Use the displayed conjugates as based boundary
loops and the handles to express the inverse product, padding by trivial
handles. This gives the claimed connected $T_j$ with $b+1$ boundaries.
We have
\begin{equation}\label{eq:comparison}
    -\chi(T_j)=\one u_j+2p_0-1,\qquad
    \norm{Wu_j}\le 2m_0\,2^{-j}.
\end{equation}
Since $M^j=\mu^jP+B^j$ for $j\ge1$ and $Pe_1$ is strictly positive,
all coordinates tend to infinity.

Now take any signed $T$. For each integer $r\ge1$ choose $j=j(r)$
large enough that $ru+u_j\ge0$. Apply the nonnegative case to the
disjoint union of $r$ copies of $T$ and one $T_j$. Subtraction of
$\one u_j$ and the reverse triangle inequality give
\[
 r\bigl(-\chi(T)-\one u\bigr)
 \ge \frac{r\norm{Wu}-\norm{Wu_j}}C-(2p_0-1).
\]
The error is uniformly bounded by \eqref{eq:comparison}. Divide by $r$
and let $r$ tend to infinity. This proves Proposition~\ref{prop:central}
without dividing by $ku$, so it includes $ku=0$ and $ku<0$.
Reversing the whole surface also gives
\begin{equation}\label{eq:abs}
                -\chi(T)\ge |\one u|+\norm{Wu}/C .
\end{equation}

\subsection{A rational supporting hyperplane}

Write $\BH(K)$ for the space of real group $1$-boundaries modulo
conjugacy and the relations $x^n=nx$ on chains. Each $a_i$ is zero
in real homology by invertibility of $I-M$. For a real column $u$ put
\[
   \gamma(u)=\sum_i u_i U_i-(ku)z\in\BH(K),\qquad
   F_k(u)=2\scl_K(\gamma(u)).
\]
Write $\Delta(u)=\inf_{\lambda\in\R}\norm{u-\lambda v}_1$ for the
distance to the frequency line.

\begin{corollary}[The frequency line]\label{cor:line}
The map $\gamma$ is injective, and
\begin{equation}\label{eq:face}
 F_k(v)=1,\qquad F_k(u)\ge|\one u|+\frac{2}{C}\Delta(u).
\end{equation}
In particular $\one u=1$ meets the unit ball of $F_k$ only at $v$.
The same holds for $(\one+r)u=1$ whenever $rv=0$ and
$\norm r_\infty<2/C$.
\end{corollary}

\begin{proof}
The dual unit ball of $\ell^1_d/\R v$ consists of the rows $r$ with
$rv=0$ and $\norm r_\infty\le1$. For each of them $W=2r$ satisfies
\eqref{eq:W}, since $rM^j=rB^j$ for $j\ge1$. Taking the supremum
in \eqref{eq:abs} gives, for each individual surface,
\[
          -\chi(T)\ge |\one u|+2\Delta(u)/C .
\]
For rational $u$ choose a positive integer $q$ with $qu$ integral
and write the coefficients of $\gamma(qu)$ as repetitions of
oriented loops. An admissible surface of degree $n>0$ in the chain
surface formula \cite[Proposition~2.74]{scl} has mixed totals $nqu$.
Cap degree-zero circles and discard closed components. Every remaining
label has infinite order, excluding disks. Divide by $nq$ and take
the infimum to get the bound for $F_k(u)$. Continuity
on the finite-dimensional span gives it for real $u$. Its right side
is positive for $u\ne0$, proving injectivity.

For the upper bound write the pure term as the single loop
$z^{-ku_j}$ using the power relation. The surface $T_j$ has common
degree one for this representative. By \eqref{eq:comparison},
$F_k(u_j)\le\one u_j+2p_0-1$. Divide by $\one u_j$ and use
$u_j/(\one u_j)\to v$ to get equality at $v$. Finally
$|ru|\le\norm r_\infty\Delta(u)$ whenever $rv=0$. Strict inequality
in the norm condition therefore forces every point of contact onto
$\R v$, where the equation of the hyperplane selects $v$.
\end{proof}

\section{\texorpdfstring{F\kern0.04emrom}{From} a frequency to an element}\label{sec:filling}

On the frequency ray the cut arc and a leaf of cost $2h_i-1$
contribute $2h_i$ per letter. To prescribe the ratio $s$, we ask
that the excess row $r=2h-2sk$ vanish on $v$. If
$\norm r_\infty\le 2/C$, the surface inequality in the proof of
Corollary~\ref{cor:line} absorbs $ru$ for every signed column $u$.
Equality in this norm bound suffices to prescribe the value.
Strict inequality will distinguish the minimizing direction.
An auxiliary attachment at $U_0=z$ makes $z$ integrally
null-homologous and fixes its ordinary commutator length.

\begin{proposition}[Filling criterion]\label{prop:criterion}
Given the data of Section~\ref{sec:words}, suppose $s>0$ and the
positive integral rows $k,h$ satisfy
\begin{equation}\label{eq:criterion}
           (h-sk)v=0,\qquad \norm{2h-2sk}_\infty\le 2/C .
\end{equation}
Put $h_0=\lceil s+1/2\rceil$ and $b_i=2h_i-1$ for $0\le i\le d$.
Then the presentation
\begin{equation}\label{eq:compressed}
    G=\langle K,x_0,y_0,\ldots,x_d,y_d\mid
              U_i=[x_i,y_i]^{b_i}\ (0\le i\le d)\rangle
\end{equation}
defines a torsion-free word-hyperbolic group satisfying
\eqref{eq:target} and \eqref{eq:rate}, with bounded gaps between exponents
attaining the lower bound.
The conclusion holds also if each power is replaced
by the boundary word of a genus-$h_i$ surface on $2h_i$ fresh generators.
\end{proposition}

\subsection{Which side is malnormal?}\label{sec:combination}

Each construction is a succession of cyclic amalgams with free groups.
The starting group $K$ is torsion-free word-hyperbolic. Projection to
$\langle z\rangle$ gives infinite order for each $U_i$, and normal forms
embed the preceding group at each step. In a virtually cyclic amalgam
of hyperbolic groups, conjugate separation on one side suffices for
hyperbolicity \cite[Corollary~2, p.~572]{km}. Here it suffices that the cyclic
subgroup on that side be malnormal, meaning it meets every conjugate
by an element outside it trivially. A finite-order element fixes a
vertex of the amalgam tree and hence is conjugate into a factor. Thus
torsion-freeness persists.

For a genus-$h_i$ leaf the boundary is a product of $h_i$ commutators
on disjoint fresh pairs. It is cyclically reduced with a signed letter
occurring just once and hence is root-free. Its cyclic subgroup is
malnormal in the free group. Indeed, an intersecting conjugate must
preserve the same axis in the free Cayley tree. The axis stabilizer
acts freely by translations and is generated by the primitive root.
This proves the required separation on the leaf side.

For \eqref{eq:compressed} the free side can carry a proper power. We
claim that immediately before each attachment, \emph{every unused
central cyclic subgroup} $\langle U_i\rangle$ is malnormal in the
current group, and any two unused subgroups are separated, meaning
that every conjugate of one meets the other trivially.

Initially $\langle z\rangle$ is a free factor of $K$. Each $U_i$ with
$i>0$ has translation length two in the free-product tree, the smallest
possible positive length since vertex types are preserved. Its axis
stabilizer acts faithfully by triviality of edge stabilizers. A reflection
would give torsion. Thus $U_i$ generates the entire axis stabilizer,
which proves malnormality. Nonzero powers of $z$ are elliptic.
For distinct positive indices, conjugacy of nonzero powers would
identify cyclically reduced syllable strings up to cyclic permutation.
This would identify two distinct signed free letters in $H$, impossible
by the embedding of $F$.

Suppose the claim holds in the current group $A$ and attach the leaf
at $U_i$. The combination theorem applies on the $A$ side. In the
new tree every nonzero power of an unused $U_j$ fixes the $A$ vertex
and no other vertex. A second fixed vertex would force it to fix an
incident edge, contrary to separation from $\langle U_i\rangle$ in $A$.
A conjugator identifying nonzero powers of remaining labels must fix
their unique fixed vertex, so it lies in $A$. This proves the induction.
When $b_i>1$, the new root $[x_i,y_i]$ lies outside $\langle U_i\rangle$
and centralizes it. Malnormality of that used subgroup is no longer
asserted.

\subsection{Cutting and the degree of a leaf}\label{sec:degree}

Use a graph of spaces with central space for $K$ and compact
once-bordered surfaces at the leaves. In \eqref{eq:compressed} these
are punctured tori. Join them by annular edge spaces, whose leaf ends
wind $b_i$ times around the torus boundary, or once in the genus-$h_i$
model. The middle circles have product neighborhoods in both models.

Place the exterior boundary of a genus-$\cl_G(z^m)$ filling of
$z^{-m}$, $m\ge1$, in the central space. This makes sense since $z$
is a product of commutators and has infinite order. Make the map
transverse to the middle circles. Compress degree-zero preimage circles
as in Section~\ref{sec:cut}, capping on the corresponding sides.
Cutting along the remaining circles preserves total Euler characteristic.
A disk would contract a nonzero power in an injective edge group or the
original boundary. Retract the half annuli to the vertex spaces.

For a connected piece $S$ mapping as a pair to a leaf of genus $p$
let $e$ be the sum of oriented boundary degrees. Then
\begin{equation}\label{eq:degree}
                      -\chi(S)\ge(2p-1)|e| .
\end{equation}
Naturality of the boundary homomorphism identifies $e$ with the
relative degree. Double the map along the boundaries. Restriction to
the interior of one target half shows that the degree is still $e$.
The target double has genus $2p$ and the source double has genus
$g=1-\chi(S)\ge1$. A fundamental polygon of the latter gives $4g-2$
triangles with edge identifications. Straighten their lifted images
equivariantly in curvature $-1$. The signed areas sum to
$4\pi(2p-1)e$ and each absolute area is at most $\pi$. Integrality
gives $(2p-1)|e|\le g-1$. Summing and using the triangle inequality
proves \eqref{eq:degree} also for the total on a disconnected side.

\subsection{A lower bound at every power}\label{sec:lb}

Write $u$ for the vector of mixed central exponent totals and $\ell_0$
for the signed total on the central side of the $U_0$ seams. Projection
with the exterior boundary included gives $ku+\ell_0=m$.
Opposite sides of a seam have opposite orientations. A unit of seam
degree costs $b_i$ in \eqref{eq:degree}, either through the genus
or through the winding. For the central pieces use
$-\chi(T)\ge|\one u|+2\Delta(u)/C$ from the proof of
\eqref{eq:face}, weakening $|\one u|$ to $\one u$. With $r=2h-2sk$,
\begin{equation}\label{eq:lower}
\begin{aligned}
  2\cl_G(z^m)-1
   &\ge \one u+2\Delta(u)/C+\sum_{i=1}^d b_i|u_i|+b_0|\ell_0|\\
   &\ge 2hu+2\Delta(u)/C+2s\ell_0\\
   &\ge 2sm+\bigl(2/C-\norm r_\infty\bigr)\Delta(u).
\end{aligned}
\end{equation}
The second line uses $b_i>0$ and $b_0\ge2s$. The last uses $rv=0$,
so $|ru|\le\norm r_\infty\Delta(u)$. No sign restriction on $u$ or
$\ell_0$ is needed. Even at equality in \eqref{eq:criterion} this
gives $\cl_G(z^m)\ge\lceil sm+1/2\rceil$.

\subsection{One boundary in every odd degree}\label{sec:odd}

For odd $b\ge1$ take the permutations $X(j)=j+1$ and $Y(j)=-j$ of
$\Z/b$. They act transitively and $[X,Y]$ is translation by two, a
single cycle. The corresponding connected cover of the punctured torus
has one boundary and Euler characteristic $-b$. For $b=b_i$ this gives
a genus-$h_i$ filling of $U_i$ across the annulus with seam degree one.
In the genus-$h_i$ model use the leaf itself. In particular $\cl_G(z)\le h_0$.

For each comparison surface $T_j$ attach one such filling, oppositely
oriented, at each mixed boundary. This leaves the single boundary
$z^{-n_j}$ and gives genus $p_0+hu_j$. Since $(h-sk)u_j=(h-sk)Du_j$,
\eqref{eq:comparison} with $W=D$ yields
\begin{equation}\label{eq:upper}
  \frac{\cl_G(z^{n_j})}{n_j}
       \le s+\frac{p_0+2m_0\,2^{-j}\norm{h-sk}_\infty}{n_j}.
\end{equation}
As $n_j\to\infty$, \eqref{eq:upper} and \eqref{eq:lower} give
$\scl_G(z)=s$. The presentation
\eqref{eq:compressed} uses $d+2+2(d+1)=3d+4$ generators and
$d+(d+1)=2d+1$ relators.

The degrees $n_j$ grow exponentially. To control the intervening
powers, consider the infinite word
$\omega=\lim_j\phi^j(a_1)$. The words are nested prefixes of
unbounded length, and $\phi(\omega)=\omega$. Let $w_\ell$ be its
prefix of length $\ell\ge1$. Since $\phi(w_\ell)$ is a longer prefix,
\[
    \phi(w_\ell)=w_\ell y_\ell,\qquad
    y_\ell=w_\ell^{-1}tw_\ell t^{-1}=[w_\ell^{-1},t]\quad\text{in }H.
\]
In particular $y_\ell$ is a nonempty legal word. Put
$u(\ell)=c(y_\ell)=(M-I)c(w_\ell)$ and $d_\ell=ku(\ell)$,
with $d_0=0$. Each successive difference $d_\ell-d_{\ell-1}$
is one of the positive integers $k(M-I)e_i$, since $M$ has positive
integral entries and $d\ge2$. Let $B_*$ be their maximum.

Apply \eqref{eq:telescope} to $y_\ell$ with one handle. Filling
the mixed boundaries gives
$\cl_G(z^{d_\ell})\le1+hu(\ell)$. Put $\epsilon=\norm{h-sk}_\infty$.
For $\epsilon>0$ take $W=2(h-sk)/\epsilon$ as in the proof of
Corollary~\ref{cor:line}. The legal-word estimate gives
\[
       |(h-sk)u(\ell)|\le 2L\epsilon\le 2L/C<1/4 ,
\]
also true for $\epsilon=0$. Hence $\lceil sd_\ell+1/2\rceil
=1+hu(\ell)$, and the lower bound proves equality. For $d_\ell\le m
<d_{\ell+1}$, use subadditivity and $\cl_G(z)\le h_0$ on the remainder.
Including $\ell=0$, we obtain
\[
   \cl_G(z^m)-ms\le 5/4+(B_*-1)(h_0-s).
\]
This proves Proposition~\ref{prop:criterion}.

There is a complementary phenomenon when $\epsilon<1/C$.
To see which exponents can miss the lower bound, put
$p=\cl_G(z^m)$. If $\ell_0\ne0$, retaining the term
$(b_0-2s)|\ell_0|$ in \eqref{eq:lower} gives $p-ms\ge h_0-s$.
If $\ell_0=0$, the odd integer $2p-1-2hu$ is at least
$2\Delta(u)/C$ and hence at least one. As $|(h-sk)u|\le\epsilon\Delta(u)$ we obtain
\[
  2p-1-2ms\ge(1-C\epsilon)(2p-1-2hu)\ge1-C\epsilon .
\]
In particular
\[
 \min\{h_0-s,1-C\epsilon/2\}
 \ \le\ \inf_{m\ge1}\bigl(\cl_G(z^m)-ms\bigr)
 \ \le\ \min\{h_0-s,1\}.
\]
For the upper bound use $m=1$ and the prefixes $w_\ell=\phi^j(a_1)$,
for which $(h-sk)u(\ell)=(h-sk)M^j(M-I)e_1\to0$.
The rows in \eqref{eq:rows} make $\epsilon$ arbitrarily small with
$C$ fixed. For irrational $s$ and $\epsilon<1/C$ both entries in
the lower minimum exceed $1/2$. Choose $\delta>0$ smaller than
the excess of that minimum over $1/2$. When the fractional part
of $ms+1/2$ lies in $(1-\delta,1)$, the rounded lower bound lies strictly
below $p$. These exponents have bounded gaps, since the inverse
iterates of this open interval under rotation by $s$ cover the
circle and admit a finite subcover.

Finally, take any one-boundary genus-$p$ filling with $p\ge1$ in any
group. On its first handle use $X,Y$, and on every other handle use
the identity permutations. The connected degree-$b$ cover has one
boundary and genus $(b(2p-1)+1)/2$. Divide by $b$ and let odd $b$
grow. This proves $\scl\le p-1/2$ and hence the asserted optimality
for positive stable commutator length.

\section{Choosing the substitution and the two weights}\label{sec:weights}

Fix a number field $E\subset\R$ with its given embedding.
A substitution with dominant eigenvalue $s$ would require $s$ to
dominate its conjugates. Instead we select the frequency line once
for the field $E$. Multiplication by any $s\in E$ then determines
a second matrix acting by $s$ on that line. Only the weights will
depend on the positive element to be realized.

\subsection{A rational algebra and a positive projection}

Assume first that $d=[E:\Q]\ge2$. Choose a primitive element $\theta$
with monic minimal polynomial $f$. Let $A$ be its rational companion
matrix with superdiagonal ones and the negatives of the lower
coefficients in the last row. With $g(X)=f(X)/(X-\theta)$,
separability gives the spectral projection $P=g(A)/g(\theta)$
onto the $\theta$-line. It has rank one and lies in the real span
of $I,A,\ldots,A^{d-1}$.

Conjugate $A,P$ simultaneously by a rational invertible matrix so that
\begin{equation}\label{eq:uniform}
             0.95/d<P_{ij}<1.05/d\qquad(1\le i,j\le d).
\end{equation}
A real change of basis takes $P$ to the constant matrix with entries
$1/d$ by matching images and kernels. Rational changes are dense and
the inequalities are open. Keep the notation $A,P$ in these coordinates.
For $s=f_s(\theta)$ with $f_s\in\Q[X]$ put $S=f_s(A)$. This rational
matrix satisfies
\begin{equation}\label{eq:action}
                         SP=PS=sP .
\end{equation}
For $E=\Q$ instead take $d=2$, $A$ the all-ones matrix,
$P=A/2$ and $S=sI$. Both \eqref{eq:uniform} and \eqref{eq:action}
still hold.

For $d=[E:\Q]\ge2$, the coordinates of $v$ form a rational basis
of $E$. Before the rational change of basis a right eigenvector is
$(1,\theta,\ldots,\theta^{d-1})\tr$. The change of basis and
normalization by a nonzero element of $E$ preserve this property.
Consequently the point exposed in Corollary~\ref{cor:line}, in the
rational coordinates $\gamma(e_i)$, generates exactly $E$. In
particular this section of the ball cannot be a rational polyhedron.

\subsection{Integral matrices with transverse contraction}

Clear denominators in the powers of $A$ to obtain integral matrices
$E_1,\ldots,E_b$ with $P=\sum_i\beta_i E_i$ for real $\beta_i$.
They commute with $P$ and act by scalars on its image. There are
arbitrarily large positive integers $N$ and integers $m_i$ such that
\begin{equation}\label{eq:approx}
           M=\sum_i m_i E_i,\qquad \norm{M-NP}_1<1/10 .
\end{equation}
Indeed, divide the unit cube into $Q^b$ boxes of side $1/Q$ and
consider the fractional parts of $j(\beta_1,\ldots,\beta_b)$ for
$0\le j\le Q^b$. Two lie in the same box. Their positive index
difference $N$ gives errors $|N\beta_i-m_i|<1/Q$. For large $Q$ the
sum of the matrix norms divided by $Q$ is less than $1/10$.
If the differences stay bounded along a subsequence, one recurs and
gives exact integrality, so its multiples work.

Write $MP=PM=\mu P$. Applying \eqref{eq:approx} to $v$ gives
$|\mu-N|<1/10$. With $B=M-\mu P$ we have $PB=BP=0$ and
\[
       \norm B_1\le\norm{M-NP}_1+|\mu-N|\norm P_1
                    <(1+1.05)/10<1/2 .
\]
For fixed $d$ and sufficiently large such $N$, we have $\mu>1$ and
\begin{equation}\label{eq:counts}
   0.9N/d<M_{ij}<1.1N/d,\qquad
   0.9N<\sum_i M_{ij}<1.1N .
\end{equation}

\subsection{Fitting words to the columns}\label{sec:search}

Put $w_0=\lfloor N/32\rfloor$. In column $i$ reserve two copies of
$a_i$ for the endpoints and uniformly permute the remaining multiset
in the interior, independently across columns. We show that for all
sufficiently large candidates a choice with no repeated internal
window exists.

For two different windows of length $w_0$ in one word, order their
starts and expose their union in increasing order. At each position
of the later window its required mate in the earlier one has already
been exposed, even if the windows overlap. For different words expose
one window first. At most two required positions are fixed endpoints.
At each other position sampling without replacement bounds the
conditional probability of a match by
\[
             \frac{1.1N/d}{0.9N-2-2w_0}<\frac34
\]
for large $N$, since $d\ge2$. The union bound for a collision is at
most $(1.1dN)^2(3/4)^{w_0-2}$, which tends to zero.

In either orientation a cyclic relator consists of a long block of
one sign and a segment $t a_i^{\pm1}t^{-1}$. A segment of length
$2w_0+3$ meets at most one such short segment since $m_*\ge3w_0$.
It contains at least $2w_0$ long-block letters in at most two intervals,
so it contains an internal window. An equal segment at another indexed
cyclic start places that window in a long block too, since $w_0\ge2$
and the isolated letter is flanked by stable letters. The sign selects
the orientation, and reversing and inverting negative windows reduces
to positive uniqueness. The image and offset determine the original
cyclic start. Thus distinct indexed starts have common prefix shorter
than $2w_0+3$. For large $N$ we have $6(2w_0+3)<0.9N$, giving $C'(1/6)$.

These estimates give a finite search for the words.
First choose a rational basis satisfying \eqref{eq:uniform} by
enumeration. Order the tuples $(N,m_1,\ldots,m_b)$ with $N>0$ by
maximum absolute entry. Besides \eqref{eq:approx}, \eqref{eq:counts}
and $\mu>1$, require $M_{ii}\ge2$ for all $i$ and
\[
 w_0\ge2,\qquad 3w_0\le m_*,\qquad L<2m_*,
 \qquad 6(2w_0+3)<0.9N ,
\]
where $m_*,L$ are the extreme column sums. Require also that the
denominator in the conditional bound be positive, that the bound
be less than $3/4$ and that $(1.1dN)^2(3/4)^{w_0-2}<1$.
All these comparisons are exact in the real algebraic numbers.
For the first such tuple the union bound guarantees that some
permutation of the interiors works. Finite enumeration finds one
with the prescribed endpoints, distinct internal windows and strict
$C'(1/6)$ inequalities for all signed cyclic shifts.

\subsection{Exact ratios with integer weights}

Now fix $s>0$ in $E$ and let $q$ be a positive integer clearing the
denominators of $S$. For $r\ge1$ take
\begin{equation}\label{eq:rows}
             k=q\one M^r,\qquad h=q\one M^r S .
\end{equation}
Both rows are integral. The right and left actions in \eqref{eq:action}
have different roles. The first gives $(S-sI)v=0$, so $(h-sk)v=0$
exactly. The second kills the entire growing term in the error,
\[
 h-sk=q\one B^r(S-sI),\qquad
 \norm{h-sk}_\infty\le q\,2^{-r}\norm{S-sI}_1 .
\]
Each $k_i$ tends to infinity by positivity of $P$, so each $h_i$
is eventually positive, even if $S$ has negative entries. The words
and hence $C$ are already fixed. Choose $r$ with $h>0$ and
$2q\,2^{-r}\norm{S-sI}_1<2/C$. This proves \eqref{eq:criterion}.

\begin{proof}[The intermediate presentation for \eqref{eq:target}]
Take $E=\Q(s)$ for a single positive input and apply
Proposition~\ref{prop:criterion}. A minimal polynomial and an isolating
interval suffice to carry out the choices. The identity realizes zero.
For a finite list take the free product of the groups for the positive
entries, using an infinite cyclic group if there are none. This is
torsion-free word-hyperbolic. Inclusion and retraction in opposite
directions preserve the commutator length of every power in each factor,
and hence the stable length.
\end{proof}

For example, if only the degree $d\ge2$ is prescribed, every
leaf can be a punctured torus, so all $b_i=1$.
Take $\theta=2^{1/d}$, of degree $d$ by Eisenstein. By the basis
property above, choose an integral row
$b$ with $bv=c\theta$ for a positive integer $c$ by clearing
denominators. Set $h=\one$, $k=N'\one+b$ and $s=1/(N'+bv)$.
For large integers $N'$ we have $k>0$, $0<s<1/2$ and
$2h-2sk=2s((bv)\one-b)$ tends to zero and vanishes on $v$.
Thus \eqref{eq:criterion} applies with $h_0=1$.
The identity $\theta=(1/s-N')/c$ proves the degree claim.

\section{Keeping a prescribed generator}\label{sec:two}

The mixed attaching relations in \eqref{eq:compressed} allow us to
eliminate all the $a_i$. To reduce the remaining generators to two
we embed the group in a larger one. The danger is that a surface using the
new relations might have smaller genus. We arrange that one new
letter occurs with a uniform sign on each new disk. Cutting along
that letter forces alternating orientations around each interior
polygon. Long strings of bigons would cancel two disks, leaving
enough corners to pay for filling the other polygons over the old
group.

\begin{proposition}[Preserving surface cost]\label{prop:two}
Let $A$ have a finite presentation
$\langle a,c_1,\ldots,c_r\mid \mathcal R\rangle$, where $a$ has infinite
order. There is an effective embedding into a group $B$ presented on
$a,x$ with $|\mathcal R|$ relators. Its image is malnormal and
undistorted. If $A$ is torsion-free, so is $B$. If $A$ is
word-hyperbolic, so is $B$.

For any finite list of nontrivial elements of $A$ with sum zero in
$H_1(A;\Z)$, the least $-\chi$ of an oriented surface with exactly
those boundary labels is unchanged. Here disconnected surfaces are
allowed, closed components are omitted and the empty list has cost
zero. In particular
\[
  \cl_B(g)=\cl_A(g)\quad(g\in[A,A]),\qquad
  \scl_B(c)=\scl_A(c)\quad(c\in\BH(A)).
\]
\end{proposition}

\begin{proof}
Take a classifying space $X$ with the given presentation complex as
its two-skeleton, obtained by attaching cells of dimension at least
three. This choice will also let us compare second homology.

There is a computable integer $H$ such that a word of length $l$ in
the given generators representing an element of $[A,A]$ has commutator
length at most $Hl$. Indeed its exponent vector lies in the lattice
spanned by the exponent vectors of the relators. Choose a basis of
that lattice and express it in the given spanning set. The coordinate
map in the basis is linear on the real span, so the sum of the absolute
coefficients needed in the spanning set is at most a computable
constant times $l$. Append the corresponding inverse relators to
balance the word and use Section~\ref{sec:comparison}.

Take $H\ge1$. Choose an even $m$ and $r$ strings of signs
$(\epsilon_{i1},\ldots,\epsilon_{im})$, each with sum zero, such that
all internal length-$w$ windows are distinct across strings and offsets,
where
\[
        w=\lceil\sqrt m\rceil,\qquad
        \lfloor m/w\rfloor> 8(2H+4).
\]
For independent fair signs two specified distinct windows agree with
probability $2^{-w}$, by exposure in order even for overlapping
windows. Conditioning the at most two strings involved to be balanced
costs a factor at most $(m+1)^2$, by the central binomial coefficient.
The union bound $(rm)^2(m+1)^2 2^{-w}$ tends to zero, so finite search
suffices. Put $l=m+1$. Adjoin a circle $x$ to $X$ and attach disks along
\begin{equation}\label{eq:code}
     x a^{\epsilon_{i1}}x a^{\epsilon_{i2}}\cdots
          x a^{\epsilon_{im}}x c_i^{-1}\qquad(1\le i\le r).
\end{equation}
Write $X'$ for the resulting space and $B$ for its fundamental group.
Eliminating the $c_i$ in the given presentation gives the asserted
presentation size.

\smallskip
\noindent\emph{Counting corners.}
Represent each prescribed boundary by a fixed word in the old
loops and $x$. On a connected oriented surface $S$ with those
boundaries, or on a sphere, fix a homotopy class of maps to $X'$
relative to the boundary. Choose one point in the interior of each
new disk. Among transverse representatives minimize the total
number $N$ of inverse images of these points. Excise small open
disks there and retract the punctured target disks onto their rims.
Equivalently, by expanding the small disks in the target, we may
take the excised disks to map by characteristic maps, with either
orientation. The complementary surface maps to $X\vee S^1_x$,
and its $N$ new rims read \eqref{eq:code} or its inverse.

Cut along the arc components of the preimage of a regular point of
$S^1_x$ away from the vertex. Each arc pairs opposite occurrences of
$x$. The closed preimage curves can be left in place. Collapse $S^1_x$
to obtain a surface $Y$ over $X$. If the exterior boundaries have $e$
occurrences of $x^{\pm1}$ in all, with $e=0$ for a sphere, then
\begin{equation}\label{eq:cutcode}
      -\chi(S)=-\chi(Y)+(lN+e)/2-N.
\end{equation}
Call the intervals between successive arc endpoints corners. Each rim
has $m$ ordinary corners labelled $a^{\pm1}$ and one marked corner
labelled $c_i^{\pm1}$. Along a boundary of $Y$ made up of rim corners
the two rim orientations alternate, so the number of corners is even.
Call a two-corner boundary \emph{simple} if both corners are ordinary
and their exponents cancel. Let $f$ count such boundaries and put
$R=lN-2f$.

No $w$ consecutive ordinary corners of a rim all belong to simple
boundaries. Otherwise the arcs pair that interval with a consecutive
interval in the reverse direction on one opposite rim. Indeed both
arcs at a simple corner lead to the same opposite corner, and adjacent
corners share an arc. Reading both rims in the orientation of
\eqref{eq:code} gives equal sign windows. Thus the rims are copies of
the same relation with opposite orientations, joined at identical
positions. In particular one joining arc has its ends at the
same parameter value on the two attaching maps.

Here the cancellation must be a homotopy relative to the boundary.
Take a closed disk neighborhood of the two disks and this one arc.
It retracts onto their union. Perform the retraction on an inner
disk, using the outer collar to trace the retraction homotopy of
the boundary and keeping the outer edge fixed. The collar maps
into the wedge, since the boundary moves only as far as the rims
and the arc. The arc maps to a point. Thus on the inner disk the
map factors through the parameter disk of a single relation, with
the two copies traversed in opposite orientations. Its boundary
goes once round the parameter circle and back from the same point.
This backtrack bounds a disk in the parameter circle. The two
fillings are homotopic rel boundary in the contractible parameter
disk. Composing with the characteristic map and keeping the collar
unchanged removes both inverse images. This contradicts minimality
even on a sphere, without any assumption on $\pi_2(X')$.
Taking disjoint windows on each rim now gives
\begin{equation}\label{eq:surplus}
                    R\ge N\lfloor m/w\rfloor .
\end{equation}

Suppose $N>0$. Every component of $Y$ has boundary. For a disk or
sphere $S$, at most $e+1$ disks of $Y$ meet the exterior. This also
holds when $e=0$ and all exterior labels are nontrivial in $A$,
since a disk meeting an uncut exterior would contract its label in $X$.
At most $N$ disks touch marked corners. Any other disk either has a
simple boundary or uses at least four of the $R$ remaining corners,
since $a$ has infinite order in $A$.
Thus in these cases $\chi(Y)\le e+1+N+f+R/4$, and
\begin{equation}\label{eq:diskcode}
                -\chi(S)\ge R/4-2N-e/2-1 .
\end{equation}
For a sphere or a disk with $e=0$ this is impossible. Consequently
$A$ embeds in $B$ and every sphere is homotopic into $X\vee S^1_x$.
The wedge is aspherical, so $\pi_2(X')=0$. In the universal cover
of $X'$ the components over $X$ are contractible by injectivity.
Collapsing each of these subcomplexes to a separate point gives a
homotopy equivalent two-dimensional complex (by the CW gluing lemma).
It is simply connected with trivial $\pi_2$, hence contractible by
Hurewicz and Whitehead. Its only possible nontrivial cell stabilizers
are conjugates of $A$ at the collapsed vertices. If $A$ is torsion-free,
a finite cyclic subgroup of $B$ would act freely on this contractible
two-complex. This rules out nontrivial torsion by the infinite integral
cohomological dimension of a nontrivial finite cyclic group.

\smallskip
\noindent\emph{Disk area.}
For a disk, \eqref{eq:diskcode} gives $N=O(e)$. We now know that
$\pi_2(X')=0$, so two maps of a subdisk agreeing on its boundary
are homotopic relative to that boundary. An outermost closed level
curve bounds a disk whose boundary maps to a point. Replacing the
disk by the constant map shows by minimality that it contains no
rim. Push the replacement slightly off the level, including a small
collar, to remove all such curves.

Every component of the union of the new disks and the pairing arcs
meets the exterior circle. Otherwise the outer frontier of a thin
regular neighborhood of a detached component bounds a disk
containing at least one new disk. This frontier misses all arcs
and hence misses the chosen level of the $x$-circle. The complement
of that point in $X\vee S^1_x$ retracts to $X$. The frontier loop
is trivial in $B$, so injectivity makes the retracted loop trivial
in $A$. Filling in $X$ and restoring the retraction on a collar
would reduce $N$.

Shrink the new disks to vertices and include the exterior circle.
The resulting plane graph is connected. Its interior faces, cut
open along any repeated edges, are disks, including in the case of
the exterior circle alone. Contracting the cut-open $x$-circle to
the vertex gives old words on these disks. Their total length is
at most the input length plus $lN$
in the given loops. If $A$ is word-hyperbolic, its linear
isoperimetric inequality fills them with linear total area.
The strips along the arcs just identify inverse letters and need
no cells. This proves hyperbolicity of $B$.

For a word of length $n$ in the enlarged generating set representing
an element of $A$, append any old word for its inverse. However
long this word is, it adds nothing to $e$, so $N=O(n)$. No arc
ends in the appended word. It therefore lies on a single face,
whose remaining sides give an old representative of length at most
$n+lN=O(n)$. This proves undistortion.
For malnormality, represent a conjugacy of nontrivial old elements
by an annulus, with a joining path representing the conjugator.
Here $e=0$ and $-\chi(S)=0$, so \eqref{eq:diskcode} and
\eqref{eq:surplus} force $N=0$. The homotopy relative to the two
boundaries preserves the class of the joining path. Thus the
conjugacy is realized with this path in $X\vee S^1_x$, where the
free factor $A$ is malnormal. The conjugator lies in $A$.

\smallskip
\noindent\emph{Recovering the genus.}
Now prescribe the list in the proposition. It bounds a surface over
$A$ by the integral homology condition. Take a surface $S$ over $B$
with this list, without closed components, and minimize $N$ in each
component as above. No exterior label is trivial in $B$ by injectivity.
Here $e=0$. Retract components with no new rims to $X$. On all other
components cut as before, adding the counts $N,f,R$ over the surface.
No arc ends on an exterior circle. Equation~\eqref{eq:cutcode} gives
\[
           -\chi(Y)=-\chi(S)+N-f-R/2 .
\]
Only the boundaries created by the cuts need filling. We retain
the $f$ simple ones, since each will contribute just one to the
boundary term in the Euler characteristic of a joint filling.

The other unmarked two-corner boundaries read $a^2$ or $a^{-2}$.
Glue as many opposite pairs as possible by annuli, discarding closed
components. No disk meets a glued circle since $a$ has infinite
order, so this does not increase cost. The $p$ unpaired circles
of this kind all have the same sign. Each rim has ordinary exponent
sum zero, and both simple boundaries and paired circles have net
exponent zero. A component made closed by the gluing thus removes
no net exponent. The $2p$ equal signs on the unpaired circles must
be offset by other ordinary corners, so $2p\le R-2p$. Every other
unmarked, nonsimple boundary uses at least four corners. At most
$N$ boundaries carry a mark. The number $b$ of remaining auxiliary
boundaries therefore satisfies
\[
             b\le f+p+(R-2p)/4+N\le f+3R/8+N .
\]

For $b>0$, multiply the inverse labels of these auxiliary
boundaries, placing the pure powers of $a$ first. Moving all powers
of $a$ to the right leaves the power $a^0$. In doing so
we conjugate each marked letter $c$ by a running power $a^j$.
The identity $a^jca^{-j}=[a^j,c]c$ costs one commutator per mark,
since a conjugate of a commutator is a commutator. There are at
most $N$ marks, one per rim. The auxiliary boundaries sum in
$H_1(A;\Z)$ to the negative of the prescribed sum, which is zero.
Thus the residual word lies in $[A,A]$. Its length is at most $N$, so
the original product costs at most $(H+1)N$ commutators.

For $b>0$ attach one connected surface with those $b$ boundaries
and genus at most $(H+1)N$. At most one new closed component arises,
so dropping it costs at most two, canceling the $-2$ in the cost
of the added surface. The result over $A$ has cost at most
\[
  -\chi(S)+N-f-R/2+2(H+1)N+b
        \le -\chi(S)+(2H+4)N-R/8\le -\chi(S)
\]
by \eqref{eq:surplus}. If $b=0$ there is nothing to fill and
$N-f-R/2\le0$ by the same estimate. Inclusion gives the reverse
inequality. With one nontrivial boundary the cost is twice the
genus minus one. The identity has length zero.

For a rational boundary chain omit finite-order terms, which vanish
modulo powers. Clear denominators and multiply further to kill the
torsion of the total class in integral homology. For a surface in
$X'$ admissible for this representative, cap degree-zero circles
and omit closed components. Each remaining boundary is a nonzero
power of an infinite-order label. The signed degrees in the chain
surface formula \cite[Proposition~2.74]{scl} make the sum of these
labels a multiple of the cleared class in $H_1(A;\Z)$, hence zero
already in $A$. This argument requires no injectivity on first
homology. Applying the result for lists keeps each signed degree
unchanged. Taking infima proves equality on rational chains, and
continuity on finite-dimensional rational spans gives it on real chains.
\end{proof}

We may keep any further generators by omitting their relations
\eqref{eq:code} and computing $H$ in the full generating set.
For example, in $G*F_j$ with $j\ge2$, retain the generators of
$G$ and one free generator $a$. Encode only the other $j-1$ free
generators. They occur in no old relator, so their elimination
leaves precisely $G*F(a,x)$. Thus one fixed free factor of rank two
will suffice for all the finite ranks in Section~\ref{sec:acc}.

\begin{proof}[Completion of Theorem~\ref{thm:main}]

For $e\ge2$ we have $d=e$. The mixed attaching relations in
\eqref{eq:compressed} eliminate $a_1,\ldots,a_d$, leaving $d+1$
relators with $z$ still a generator. Apply Proposition~\ref{prop:two}
with $a=z$. For the word presentation eliminate $z$ as well and
keep $x_0$, of infinite order by the leaf injection. This leaves
$d$ relators. In both cases the embedding preserves each
$\cl(z^m)$ and hence both conclusions about bounded gaps.

For $e=1$ the auxiliary substitution has two letters. To obtain
the one-relator word presentation we use a free product calculation
instead. Write $s=p/q$ with positive integers $p,q$, scaling both
so that $p\ge2$. Put $h_0=\lceil s+1/2\rceil$ and use the two relations
\[
  z=[x_0,y_0]^{b_0},\qquad z^q=W=[a,b][c,d]^{2p-2},
  \qquad b_0=2\lceil s+1/2\rceil-1 ,
\]
where $W$ abbreviates a word in four fresh letters. Start with
$\langle z\rangle$ and attach the two free groups in this order.
The first attachment simply gives $F(x_0,y_0)$. The second has
malnormal free side since the signed letter $a$ occurs just once in
the cyclically reduced word $W$. Thus Section~\ref{sec:combination}
applies and $z$ retains infinite order. Both syllables of $W$ in
$F(a,b)*F(c,d)$ have infinite order. A basic commutator has stable
length $1/2$ by \eqref{eq:degree} and the odd covers of
Section~\ref{sec:odd}. The product formula
\cite[Theorem~2.93]{scl} gives
$\scl(W)=1/2+(2p-2)/2+1/2=p$, whence $\scl(z)\le p/q$.

Conversely cut a filling of $z^{-M}$ as in Section~\ref{sec:degree}.
For signed central seam totals $i,j$ we have $M=i+qj$. The first
leaf costs at least $b_0|i|$. On the second leaf use a defect-one
homogeneous quasimorphism taking value $2p$ on $W$, as constructed
independently in Section~\ref{sec:dual}. Summing over pants bounds
the cost below by $2p|j|$. Thus the leaves alone cost at least
$2sM$. This also recovers the stable length given by
\cite[Theorem~4.2]{ch}. The odd cover of degree $b_0$ gives the
optimal ordinary length. As above, keep $z$ or eliminate it and
keep $x_0$ before applying Proposition~\ref{prop:two}.

For the uniform error in the rational case, write $W=UV$ for the
displayed product. For odd $N$ take the cyclic cover of a pair of
pants with boundary residues $1,1,-2$ modulo $N$, over the loops
$U,V,W^{-1}$. It has genus $(N-1)/2$ and one lift of each boundary.
Fill $U^N$ with genus $(N+1)/2$ and $V^N$ with genus at most
$(p-1)N+1$ by splitting the even exponent $(2p-2)N$ into two
positive odd integers and using the odd covers. Hence
$\cl(W^N)\le pN+1$. For even $N\ge2$ split off one copy of $W$,
giving $\cl(W^N)\le pN+2$. Thus the exponents $m=qN$ for odd
$N\ge1$ form a progression of step $2q$ on which the lower bound
$\lceil ms+1/2\rceil=pN+1$ is attained. For $m=qN+j$ with
$0\le j<q$, subadditivity gives
$\cl(z^m)\le sm+2+(q-1)h_0$, including $N=0$.

For simultaneous prescription take a free product with one factor
per distinct positive value, using the word presentations. Relator
counts add and Proposition~\ref{prop:two} retains their sum. If all
targets are zero, take $F_2$. A cyclic group has trivial derived
group, so two generators are necessary for any positive target.
\end{proof}

The seams also explain the relator counts. Before coding a single
positive target there are $e+1$ edge circles. The map from their
rational first homology to the direct sum of the vertex homologies
has rank one. The leaf boundaries vanish there, $z$ has infinite
order in central vertex homology, and for $e\ge2$ the $a_i$ vanish
over $\Q$ by invertibility of $I-M$. The graph of classifying
spaces is aspherical, since its universal cover is a tree of
contractible spaces with contractible edge spaces. Mayer--Vietoris
therefore lifts each of the $e$ independent relations among the
seam classes to second homology. Thus $b_2\ge e$. This bound adds
under free products and survives coding because $X'$ is aspherical
and $H_3(X',X;\Q)=0$.

In any presentation the number of relators is at
least the second Betti number plus the rank of the exponent matrix,
by extending the presentation complex to a classifying space. The
group constructed with $z$ as a generator has first Betti number
at most one, since $z$ dies in homology. Every generating set has at
least two elements. Thus the rank of the exponent matrix is at least
one in every presentation of this group, accounting for the extra
relation.
In fact in the word presentation $b_2=e$ and $b_1=2$ by the
same lower bound and the $e$ relators. In the named presentation
$b_2=e$ and $b_1=1$. These are statements about the constructed
groups. They give no lower bound for unrelated realizations of $s$.

\subsection{Closing the exterior boundary}\label{sec:closed}

Once the last boundary is closed, the seam degrees measure a
homology class. Prescribing one of those degrees leaves a norm
minimization problem on an affine slice.

For a group $A$ let $\norm{\cdot}_1$ on $H_2(A;\R)$ be the
simplicial seminorm, the infimum of the sums of absolute coefficients
of real singular cycles in a classifying space. For an integral
cohomology class $\eta$ put
\[
  \norm{\eta}_1^*=\sup_{\norm{\alpha}_1\le1}
                         |\langle\eta,\alpha\rangle| .
\]
For word-hyperbolic graphs of free groups with cyclic edge groups,
Calegari \cite[Theorem~3.4]{homology} proved rational polyhedrality
of the Gromov--Thurston unit ball in degree two. The surface
description below differs only by a rational normalization. In
our central vertex the ascending HNN extension has a free edge
group of rank $d\ge2$. For the range of simplicial seminorms in
general finitely presented groups see \cite[Theorem~B]{blanchitwo}.

\begin{corollary}\label{cor:cohom}
For every real algebraic $\tau>0$ of degree $e$ there is a
two-generator torsion-free word-hyperbolic group $B$ with $e$
relators and an $\eta\in H^2(B;\Z)$ with $\norm{\eta}_1^*=\tau$.
For irrational $\tau$ the unit ball in $H_2(B;\R)$ is not a
rational polyhedron. With one additional relator one can require
$\eta$ to take the value one on an integral cycle.
\end{corollary}

\begin{proof}
For a rational class $\alpha$ the seminorm equals the infimum of
$-2\chi(S)/n$ over closed oriented surfaces without spheres
representing $n\alpha$, $n>0$. Indeed, starting with a rational
representative, approximate the coefficients of any bounding
$3$-chain used to change it by rationals. Clear denominators, pair
canceling edges of the resulting signed triangles and separate
vertex links into circles. A component with $t$ triangles has
$-2\chi\le t$, and spheres represent zero. Conversely, take large
connected cyclic covers of each surface component and triangulate
by a fan in a standard commutator polygon. Orient paired edges
compatibly, with both edges incident to the fan vertex pointing
outwards. They belong to distinct pairs. Direct every diagonal
outwards from that vertex. Each triangle now admits a vertex order
inducing these directions, so the oriented singular simplices cancel
along paired edges with their parametrizations intact. In degree $j$
this takes $-2j\chi+2$ triangles per component. Division by $jn$
proves the formula.

We claim that Proposition~\ref{prop:two} preserves the simplicial
seminorm on $H_2(A;\R)$. We must control both the cost of the
replacement surface and the image of its fundamental class.

Take a closed surface over $X'$ representing a multiple of
a rational class from $X$. Minimize the number of new disks
within the homotopy class on each component as before. Its image in $H_2(X',X;\R)$ is zero.
In the relative cellular complex the coding disks form a basis in
degree two and there are no cells in degree three. For each disk the signed number of preimages of
its chosen interior point is the corresponding coefficient, and
therefore vanishes separately. Cut and pair as in Proposition~\ref{prop:two},
retaining closed components of nonpositive Euler characteristic.
The ordinary exponents sum to zero on each rim. The signed disk
counts now show that each marked generator also has exponent sum
zero. Thus the auxiliary word is balanced in the free group on
the old generators. Removing conjugations as before and pairing
inverse letters gives the genus bound $(H+1)N$ entirely in
$X^{(1)}$. The pairing annuli too can be mapped to this graph.
Only a sphere from the final filling need be discarded. Its class
vanishes by asphericity, and the cost estimate is unchanged.

For the class comparison let $Z$ be the union of $X^{(1)}$, the
new circle and the coding disks. Modulo $Z$ the two surfaces give
the same relative cycle. Indeed, subdivide along the rims and cuts.
The deleted disks, pairing annuli and added filling all map into
$Z$. On the pieces retained from the original surface, collapsing
the $x$-circle does not change the composite with $X'\to X'/Z$.
Each $c_i$ occurs once in its own coding disk and in no other one,
so $Z$ is homotopy equivalent to a graph. Hence $H_2(Z;\R)=0$
and the map $H_2(X';\R)\to H_2(X',Z;\R)$ is injective. This proves
equality of the absolute classes in $X'$.

Finally $H_2(X)\to H_2(X')$ is injective over both $\Z$ and $\R$
because $H_3(X',X)=0$. The new surface in $X$ thus represents the
required class. The surface formula gives one norm inequality,
functoriality the other, and continuity extends equality to real
classes. If the second Betti numbers agree, the integral cokernel
has rank zero and embeds in $H_2(X',X;\Z)$, a subgroup of the free
relative cellular group in degree two. The cokernel is then zero.

Now let $\tau$ be irrational. Choose an integer $q>2\tau$ and set
$s=(q/(2\tau)-1)/2$. Then $\Q(s)=\Q(\tau)$. Choose the rows in
\eqref{eq:rows} with strict inequality in \eqref{eq:criterion}. Form $A$
by \eqref{eq:compressed}, setting $b_0=1$ regardless of $s$.
Here we only use the group and the surfaces, without prescribing
the stable length of $z$. The combination argument still applies.
The group $H$ has zero second homology over $\R$ by the
Mayer--Vietoris sequence for its ascending HNN extension, since
the edge map in degree one is $I-M$. The same holds for $K$.
Thus the seam map identifies $H_2(A;\R)$ with the kernel of
the rank-one map in the relator count above. Orienting seams
on the central side, the coordinates are $(u,-ku)$, with $u\in\R^e$.
The functional $\lambda(u)=ku$ is integral, being the negative of
one seam coordinate.

Cut a closed representative along the seams, compressing degree-zero
circles as before. This preserves its class since the caps cancel
and spheres are null-homologous. Keep all other closed components.
On the central pieces apply the surface inequality in the proof of
\eqref{eq:face}. Adding the leaf bounds \eqref{eq:degree} and taking
the infimum in the closed surface formula gives, for $r=2h-2sk$,
first on rational classes and then by continuity on real classes,
\[
\begin{aligned}
 \tfrac12\norm{u}_1^{\rm simp}
 &\ge \one u+2\Delta(u)/C+\sum_{i=1}^e b_i|u_i|+|ku|\\
 &\ge (2s+1)ku+(2/C-\norm r_\infty)\Delta(u).
\end{aligned}
\]
Here the superscript distinguishes the simplicial norm from the
coordinate norm. Applying this also to $-u$ shows nondegeneracy.
Conversely, close the comparison filling of Section~\ref{sec:odd}
at its last boundary by a surface of cost at most $n_j+1$ in the
new torus leaf. For odd $n_j$ use one cover, and for even $n_j$
join two odd covers by a pair of pants. The resulting class has
coordinates $u_j$ and half its norm is at most
$2p_0-1+2hu_j+n_j+1$. Divide by $n_j=ku_j$ and pass to the limit.
Thus $v/(kv)$ uniquely minimizes the norm on $ku=1$ and the
minimum is $2(2s+1)$.

Eliminate the letters $a_i$ and $z$ and apply
Proposition~\ref{prop:two} as for the word presentation. The $e$
relators force the second Betti number to remain $e$. By the integral
isomorphism above and the universal coefficient theorem, $q\lambda$
is evaluation by an integral cohomology class on $B$. Its dual norm
is $q/(2(2s+1))=\tau$. A rational polytope would give a rational
maximum to every integral functional.

For $\tau=p/q$ with $p,q$ positive integers, start with a closed
orientable surface of genus $q+1$. Its fundamental class has norm
$4q$ by \cite[Theorem~1.14]{scl}. The same embedding applied to its
one-relator presentation preserves second homology and its norm.
Take the functional with value $4p$ on the fundamental class.

For the last assertion take the free product of $B$ with a closed
orientable surface group of genus $g\ge2$ such that $1/(4g-4)\le\tau$.
In degree two the homology is the direct sum and the norm is the
sum of the norms. Indeed, join the two classifying spaces by an
interval. Cutting a surface over an interior point and capping
preserves the two projected classes without increasing total cost.
Disjoint union gives the reverse bound. Extend the functional by
giving value one to the new fundamental class. Its dual norm is
$\max\{\tau,1/(4g-4)\}=\tau$. Apply the embedding once more.
The second Betti number and relator count are both $e+1$, so the
integral isomorphism and isometry again apply.
\end{proof}

For a single cyclic amalgamation along infinite-order elements
of the two derived groups, with both vertex groups having zero
real second homology, Heuer and L\"oh \cite[Theorem~6.14(1)]{hl}
compute the norm of the canonical class. Here the seam map has
rank $e$. In the irrational case, fixing $ku=1$ leaves $e-1$
free coordinates. The unique minimizer $v/(kv)$ is irrational,
since normalizing it to have coordinate sum one recovers $v$.
The calculation gives an irrational dual norm without producing
an integral homology class of irrational norm.

\section{Accumulation in one group}\label{sec:acc}

To vary the element while keeping the group fixed, we need a
word whose stable length contains a contribution from the old
group and a second contribution that we can vary independently.
For $A$ infinite cyclic on $a$ and $u=1$ the word below is the one in
the Texas Experimental Geometry Lab notes \cite{texas}, with
$b=t$. The notes credit Jiangcheng Tang with the experimental
formula, mention an unwritten proof and record the sequence
converging to $3/4$. Cutting at the four occurrences of $t^{\pm1}$
explains how an arbitrary group $A$ contributes to the formula.

\reserveheight{15\baselineskip}
\begin{proposition}[Four turns]\label{prop:turns}
Let $a$ have infinite order in a group $A$, and take integers
$n,m\ge2$ and $u\ge1$ with $a^{u-1}\in[A,A]$. In $A*\langle t\rangle$
with $t$ a fresh free generator, put
\[
  P=a^{n-1},\quad Q=a^{-n},\quad R=a^{um},\quad S=a^{u(1-m)},
  \qquad w=P t R t^{-1} Q t S t^{-1}.
\]
Then $w$ is in the commutator subgroup, has infinite order by the
normal form, and satisfies
\begin{equation}\label{eq:turns}
 \scl_{A*\langle t\rangle}(w)
   =\scl_A(a^{u-1})+1-\frac1{2n}-\frac1{2m}.
\end{equation}
\end{proposition}

\begin{proof}
In a minimum genus filling of $w^N$ cut along the $2N$ arcs over a
point of the $t$-circle. First compress closed preimage curves as in
Section~\ref{sec:cut}. Each arc pairs a positive and a negative $t$.
Thus each boundary of the cut surface over $A$ is made entirely of
$P,Q$ or entirely of $R,S$, with at least one syllable. A disk of the
first kind needs at least $n$ copies of $P$ and $n-1$ of $Q$, since
the exponents must sum to zero. The second kind needs at least $m-1$
copies of $R$ and $m$ of $S$. There are at most $N/n+N/m$ disks.
The other pieces have total exponent $(u-1)N$ in $a$.

The cost of the remaining pieces is at least $2N\scl_A(a^{u-1})$.
This follows from nonnegativity if the stable length is zero, in
particular if $u=1$. Otherwise the construction in
Section~\ref{sec:dual} gives a homogeneous quasimorphism $\Psi$ of
defect one with $\Psi(a^{u-1})=2\scl_A(a^{u-1})$. Homogeneity makes
the total boundary value $N\Psi(a^{u-1})$, so the pants estimate
as in \eqref{eq:pants} gives the claim. Adding the arc cost and
subtracting the disks proves the lower bound after division by $2N$
and passage to the limit.

For the other direction take $N$ divisible by $2n$ and $2m$. On the
first side make $N/n$ disks, each with $n$ copies of $P$ and $n-1$ of
$Q$. On half use a cyclic order with just one run of each letter and
on half use $n-1$ runs of each, isolating the minority letters. The
remaining $N/n$ copies of $Q$ go in one cycle. On the second side use
$N/m$ disks with $m-1$ copies of $R$ and $m$ of $S$, again dividing
equally between one and $m-1$ runs. Put the remaining $N/m$ copies of
$R$ in one cycle. The two remaining cycles read $a^{-N},a^{uN}$.
A pair of pants joins them to a genus-$\cl_A(a^{(u-1)N})$ filling,
using a disk when $u=1$.

In each alphabet every directed transition, including each loop,
now occurs $N/2$ times. Indeed each change of a given direction on
the first side occurs $(N/2n)(1+n-1)$ times, and row sums are $N$.
The same count with $m$ applies on the second side. Leave a short
interval at each transition. Attach untwisted bands in any bijections
between the two rows of the following table, column by column.
\[
 \begin{array}{c|cccc}
    &1&2&3&4\\ \hline
    P,Q&P\to P&P\to Q&Q\to P&Q\to Q\\
    R,S&S\to R&R\to R&S\to S&R\to S
 \end{array}
\]
For instance a band at $P\to Q$ joins $P$ to $R$ by $t$ and $R$ to
$Q$ by $t^{-1}$. The other columns enforce precisely the other allowed
adjacencies. Thus every exterior boundary reads a positive power of
$w$ and the total degree is $N$. Each band costs one, so the cost is
\[
       2N-N/n-N/m+2\cl_A(a^{(u-1)N}).
\]
No component is closed since every piece carries syllables, and no
disk can bound a power of $w$. The surface formula
\cite[Proposition~2.10]{scl} gives the upper bound as $N$ grows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:acc}]
For $s>0$ start with the element of stable length $s$ in
Theorem~\ref{thm:main} and
apply \eqref{eq:turns} repeatedly with $u=2$, taking the preceding
word as the new $a$. For $s=0$ start in an infinite cyclic group with
$u=1$ on the first step, and use $u=2$ thereafter. The empty sum at
zero is realized by the identity.

Each step adds a free letter. For $j\ge2$ the construction after
Proposition~\ref{prop:two} embeds $G*F_j$ in $G*F_2$ preserving
ordinary commutator length on the derived group. For stable length
alone one can also take an isometric homomorphism $F_j\to F_2$
from \cite[Corollary~3.17]{cw} and apply \cite[Theorem~B]{fp} to
its free product with the identity of $G$. One free letter is
handled by retraction. For $s=0$ embed the entire free group in
$F_2$. The embedding may depend on $j$, but the target group is
fixed. Inclusion and retraction give the same values in $G*F_4$.

The choices $(n,m)=(2,m)$ and $(4,4)$ give the first sequence and its
limit. Two copies of $(4,4)$ followed by $(n,n)$ give \eqref{eq:acc}
for finite $n$. For the limit replace $(n,n)$ by two copies of $(2,2)$.

For $s>0$ in the two-generator assertion, start with the word presentation
and take the free product with $F_2$, which adds no relators. Apply
the embedding once for the entire family. For the last assertion take
the free product of the group realizing $\xi$ on $z$ with the one for
$s=\xi-3/4$, and keep $z$ in the embedding. Retractions preserve the
lengths in both factors and $\Q(s)=\Q(\xi)$. When $\xi=3/4$ the
second factor is free, so only the two relations for $\xi$ remain.
\end{proof}

Successive limits of this family correspond to letting individual
indices tend to infinity. Let $D^0$ consist of the sums in
Theorem~\ref{thm:acc},
including the shift $s$, and let $D^{r+1}$ consist of the accumulation
points of $D^r$ as a set of real numbers. Then $D^r$ consists precisely
of sums in which at least $r$ indices are infinite, with $1/\infty=0$.
For $r=0$ this convention adds no values. A term with one infinite
index and a finite index $n$ is obtained with $(2n,2n)$, and a term
with both indices infinite is the sum of two terms with $(2,2)$.

For the induction, replace one infinite index by increasing integers
to obtain a strictly increasing sequence. Conversely, in any convergent
sequence of distinct sums the number of terms is bounded, since each
term costs at least $1/2$. Pass to a subsequence fixing that number and
the positions of the infinite indices. Each remaining index can be
taken constant or tending to infinity. At least one tends to infinity
since the sums are distinct. This proves the assertion. In particular
\[
       \min D^{2j}=s+j,\qquad
       \min D^{2j+1}=s+j+3/4\qquad(j\ge0).
\]
Indeed $k$ terms with at least $r$ infinite indices cost at least
$k/2+r/4$, attained for $k=\lceil r/2\rceil$ with all remaining
indices equal to two. These minima concern the displayed family
only. They give upper bounds for the corresponding infima for the
whole spectrum.

The larger shift in \eqref{eq:acc} also admits an explicit
description with two conjugating letters, using Calegari's
rank-four family. For $s>0$ take $G,z$ from
Theorem~\ref{thm:main} and let
$J=G*F(a,b,c,d)$, with four fresh free generators. For $n\ge3$ put
\[
       v_n=a^n b^n a^{1-n} b^{1-n},\qquad
       w_n=a^{-1}c b^{-1}c^{-1}d v_n d^{-1}.
\]
The word $w_n$ is cyclically reduced, nonempty and balanced.
The three-term chain $A_n=a^{-1}+b^{-1}+v_n$ is null-homologous
as a whole, since $v_n$ has exponent sums $(1,1)$. In Calegari's
\emph{Scl, sails, and surgery}
\cite[Proposition~4.5 and the following $F_4$ identity]{surgery},
take $\alpha_1=\beta_1=n$ and $\alpha_2=\beta_2=1-n$.
Both pairs are coprime with sum one, and $n>1>0>1-n$.
Since $(n-1)/n>1/n$, the second case of the proposition gives
\[
       \scl_{F(a,b)}(A_n)=1-\tfrac12(1/n+1/n)=1-1/n .
\]
The displayed $F_4$ identity immediately following the proposition
converts this chain to the element $w_n$ by the two conjugators
$c,d$. It gives $\scl_{F_4}(w_n)=\scl_{F(a,b)}(A_n)+1=2-1/n$.

Both $z$ and $w_n$ have infinite order. The free-product formula
\cite[Theorem~2.93]{scl} therefore gives
\[
        \scl_J(zw_n)=s+\scl_{F_4}(w_n)+1/2=s+5/2-1/n .
\]
The basic commutator $[a,b]$ has stable length $1/2$ by
\eqref{eq:degree} for the punctured torus and the odd covers of
Section~\ref{sec:odd}, followed by retraction to $F(a,b)$.
Use $[a,b]^4$ in place of $w_n$ to obtain $\scl_J(z[a,b]^4)=s+5/2$.
The free product $J$ is torsion-free word-hyperbolic.

\section{An eight-generator quadratic example}\label{sec:quadratic}

Two attaching circles already suffice for an irrational value.
In \eqref{eq:compressed} the powers occur on the free
surface side. Moving them to the central side gives distinct costs
$1/119$ and $1/120$ per letter at equal exterior weight. This
removes the separate attachment at $z$, at the price of a fixed
divisibility condition on the exterior and mixed boundaries.

Let $F=F(a,b)$. Define $\phi\colon F\to F$ by $\phi(a)=A$ and
$\phi(b)=B$, where the two positive words are
\begingroup\small
\begin{verbatim}
A = abbbabaaabbaabaabababbaabbbbbbbaababaababbabaabbbababaaababaabbaabaaabbababababa
B = bbababbbbabbbbbaabbaaababaaabaabbabbaabbabbbabaabaaaaaababbabbaaaaaabaabbbaaabbab
\end{verbatim}
\endgroup
The presentation is given in stages, retaining all preceding relations.
The factor $\langle z\rangle$ is infinite cyclic.
\[
\begin{aligned}
 H&=\langle a,b,t\mid tat^{-1}=A,\ tbt^{-1}=B\rangle,\\
 K&=H*\langle z\rangle,\qquad U=az,\quad V=bz,\\
 G&=\langle K,p,q,r,s\mid U^{119}=[p,q],\ V^{120}=[r,s]\rangle .
\end{aligned}
\]

\begin{corollary}[Kourovka Problem~18.40]\label{cor:quad}
This four-relator group is torsion-free word-hyperbolic and
\[
        g=z^{119}\in[G,G],\qquad
        \scl_G(g)=\frac{14440-\sqrt{1640}}{240}.
\]
In particular rationality fails even on elements, and piecewise
rational linearity fails on a rational line. There is a homogeneous
quasimorphism $\Psi$ on $G$ with
\[
 \Def(\Psi)=1,\qquad \Psi(U)=1/119,\qquad \Psi(V)=1/120,\qquad
 \Psi(g)=2\scl_G(g).
\]
Every defect-one homogeneous quasimorphism taking the indicated value
on $g$ has these same two seam values.
\end{corollary}

\subsection{The substitution and the exponent}\label{sec:genus}

The words have lengths $80,81$ and the correct endpoints.
All $143$ internal windows of length ten are distinct. Write
$R_a=tat^{-1}A^{-1}$ and $R_b=tbt^{-1}B^{-1}$. Among the $334$
indexed cyclic shifts of these relators and their inverses the
maximum common prefix of distinct shifts has length nine. In particular
$6\cdot9<83$. The incidence matrix and its spectral data are
\[
 \begin{aligned}
   M&=\begin{pmatrix}40&41\\40&40\end{pmatrix},&
   \delta&=\sqrt{1640},& \rho&=\delta/40,\\
   P&=\tfrac12\bigl(I+(M-40I)/\delta\bigr),&
   \mu&=40+\delta,& \lambda&=40-\delta .
 \end{aligned}
\]
Indeed $(M-40I)^2=1640 I$, $P$ is positive of rank one and
\[
        M-\mu P=\lambda(I-P),\qquad
        \norm{M-\mu P}_1=(\delta-40)(1+41/\delta)/2=1/2 .
\]
The normalized frequency column is $(\alpha,1-\alpha)\tr$ with
$\alpha=\rho/(1+\rho)=41-\delta$. Thus Section~\ref{sec:words}
applies with $C=652$. In particular $H$ is torsion-free
word-hyperbolic. The final presentation fails $C'(1/6)$, since
$(az)^{119}[p,q]^{-1}$ shares $236$ initial letters with its shift
by two. Instead apply Section~\ref{sec:combination} twice with
malnormality on the root-free torus side. Both central words have
infinite order in $K$ and remain so by normal forms. This proves the
group assertions.

In $H_{\rm ab}$ the relations are $39a+40b=41a+39b=0$. Thus
$b=2a$ and $119a=0$. In $G_{\rm ab}$ the first torus gives
$119(a+z)=0$, whence $119z=0$. In fact $z$ has order exactly $119$
there, since sending $(a,b,z)$ to $(1,2,-2)$ in $\Z/119$ and all other
generators to zero respects all the relations. In $G$ itself the
embedding of $K$ gives $z$ infinite order.

Take $m_0=119$ and $p_0=3358$ in Section~\ref{sec:comparison}.
Indeed $a^{119}R_a^{-39}R_b^{40}$ is balanced and has length
$119+39\cdot83+40\cdot84=6716$ before reduction.

\subsection{The unique minimizing proportion}

Use $k=(1,1)$ and the scalar row $W=(1,-\rho)$. Since $WM=\lambda W$,
$|\lambda|<1/2$ and $1<\rho<2$, condition \eqref{eq:W} holds.
Here $4L=324$ bounds the discrepancy of a legal factor. Each
marked letter costs at most two, so a partition into $b$ factors
gives $324b+2(b-1)\le326b$ in Lemma~\ref{lem:score}. Hence
$Q(w)\ge\bigl||w|_a-\rho|w|_b\bigr|/326$.
Write $(u,v,-n)$ for the signed totals in $U,V,z$, so $n=u+v$.
Equation~\eqref{eq:abs} becomes
\begin{equation}\label{eq:quadratic}
       -\chi(T)\ge |n|+\frac{|u-\rho v|}{652} .
\end{equation}
For $n>0$, put $x=u/n$ and $c=-\chi(T)/n$. Then
\[
                 c\ge E(x):=1+\frac{1+\rho}{652}|x-\alpha| .
\]
Let $a_j,b_j$ count the letters of $\phi^j(a)$, and $\ell_j=a_j+b_j$.
The eigenvector identity gives
\begin{equation}\label{eq:freq}
 \ell_j\ge80^j,\quad a_j-\rho b_j=\lambda^j,\quad
 x_j=\frac{a_j}{\ell_j}=\alpha+\frac{\lambda^j}{(1+\rho)\ell_j}.
\end{equation}
The surfaces $T_j$ of \eqref{eq:comparison} have $x=x_j$ and
$c=1+(2p_0-1)/(119\ell_j)$. Thus the closure of the attainable
$(x,c)$ meets $c=1$ in exactly $(\alpha,1)$. A singleton section
of a rational polyhedron by this rational line would be rational.
The same obstruction holds for a coordinate projection of such a
polyhedron.

For $m\ge1$ take a genus-$\cl_G(g^m)$ filling with boundary $z^{-119m}$.
Cut the two amalgams as in Section~\ref{sec:degree}. The signed central totals $u,v$
are multiples of $119,120$ respectively, with $u+v=n=119m$. Thus
$14280$ divides $v$, but the signs remain unrestricted. The two torus
degrees have absolute values $|u|/119$ and $|v|/120$. Adding
\eqref{eq:quadratic} and \eqref{eq:degree} gives
\begin{equation}\label{eq:global}
 \frac{2\cl_G(g^m)-1}{119m}\ge E(x)+\frac{|x|}{119}+\frac{|1-x|}{120}.
\end{equation}
Put $s_0=1+\alpha/119+(1-\alpha)/120$. Replacing the last two
absolute values in \eqref{eq:global} by their signed arguments gives an
affine contribution of slope $1/119-1/120=1/14280$. Therefore, for all
$x\in\R$,
\begin{equation}\label{eq:slope}
 E(x)+\frac{|x|}{119}+\frac{|1-x|}{120}
 \ \ge\ s_0+
 \left(\frac{1+\rho}{652}-\frac1{14280}\right)|x-\alpha|.
\end{equation}
The coefficient is strictly positive and there is equality at $\alpha$.
This identifies the unique real minimizer even when a seam can run in
either direction. Letting $m\to\infty$ in \eqref{eq:global} gives
\begin{equation}\label{eq:quadlower}
 \scl_G(g)\ \ge\ C_*,\qquad C_*=\frac{119}{2}s_0
     =\frac{119}{2}\left(1+\frac{\alpha}{119}+\frac{1-\alpha}{120}\right).
\end{equation}

\subsection{Matching the two attaching degrees}

The surfaces $T_j$ have the right limiting proportions, but every mixed
boundary on $T_j$ has exponent one. We need powers $119$ and $120$
simultaneously, while keeping the number of exterior boundaries small
relative to their total degree. A single cyclic cover of fixed degree
$D_*=119\cdot120=14280$ achieves both requirements.

For $j\ge1$ take $T_j$ from Section~\ref{sec:comparison}, with
$m_0=119$ as in Section~\ref{sec:genus}. By
\eqref{eq:telescope}--\eqref{eq:comparison} it has $119a_j$
boundaries labelled $U$, $119b_j$ labelled $V$, and one labelled
$z^{-119\ell_j}$. Define a homomorphism from $\pi_1(T_j)$ to $\Z/D_*$
by assigning $120$ to every $U$ boundary, $119$ to every $V$ boundary
and zero to the handle generators. Give the last boundary the residue
\[
  r_j=-120(119a_j)-119(119b_j)\equiv119b_j\pmod{D_*} .
\]
The boundary sum is zero modulo $D_*$, as required by the surface
relation. This character is defined on the source surface and need not
factor through $K$. Both letters occur for $j\ge1$, and $119,120$
generate $\Z/D_*$, so the cover is connected.

Each $U$ circle has $D_*/119$ lifts of degree $119$ and each $V$ circle
has $D_*/120$ lifts of degree $120$. Thus the map to the central space
takes every lifted mixed boundary to exactly one of the two attaching
powers, up to conjugacy.

Attach an oppositely oriented punctured torus along each such lift
using an annular collar. The exterior circle has
$b'_j=\gcd(D_*,r_j)=119\gcd(120,b_j)$ lifts of degree $D_*/b'_j$,
each reading $g^{-\ell_j D_*/b'_j}$. In particular $1\le b'_j\le D_*$.
After attaching the tori the negative Euler characteristic is
\begin{equation}\label{eq:cover}
  B_j=D_*(119\ell_j+2p_0-1)
       +\frac{D_*}{119}\,119a_j+\frac{D_*}{120}\,119b_j .
\end{equation}

Join the remaining circles by $b'_j-1$ pairs of pants mapping to the
$z$-circle, each time adding two exponents. The resulting connected
surface has one boundary $g^{-D_*\ell_j}$ and negative Euler characteristic
$B_j+b'_j-1$, hence genus $(B_j+b'_j)/2$. It follows that
\begin{equation}\label{eq:quadupper}
\begin{aligned}
 \frac{\cl_G(g^{D_*\ell_j})}{D_*\ell_j}
 &\le \frac{119}{2}\left(1+\frac{x_j}{119}+\frac{1-x_j}{120}\right)
        +\frac{2p_0-1}{2\ell_j}+\frac{b'_j}{2D_*\ell_j}\\
 &\le C_*+\frac{p_0+1/240}{\ell_j}.
\end{aligned}
\end{equation}
Indeed, the first term has slope $1/240$ in $x_j$, and
\eqref{eq:freq} gives $|x_j-\alpha|\le1/\ell_j$. The other two terms
sum to at most $p_0/\ell_j$. Since $\ell_j\ge80^j$, this subsequence of
powers gives $\scl_G(g)\le C_*$ by subadditivity. Together with
\eqref{eq:quadlower} this yields
\[
       \scl_G(z^{119})=C_*=\frac{14280+119+\alpha}{240}
                        =\frac{14440-\sqrt{1640}}{240}.
\]
The integer $1640$ lies strictly between $40^2$ and $41^2$.

The same cover gives bounded excess for this particular $g$ as well.
Use the genus-one words $y_\ell$ of Section~\ref{sec:odd} in place
of $\phi^j(a)^{119}$, with counts $a',b'$ and $l=a'+b'$. Use
the same residues on mixed circles and their negative sum on the
exterior circle. Both counts are positive since $M-I$ is strictly
positive here, so the cover is connected. Attach the tori and join
the $f_\ell\le D_*$ exterior lifts over the $z$-circle. The boundary
reads $g^{-120l}$. The genus estimate gives
\[
 \cl_G(g^{120l})-120l C_*
 \le \frac{D_*+f_\ell+a'-\alpha l}{2}
 \le D_*+\frac{162}{1+\rho}.
\]
Before joining, the cost is $D_*(l+1+a'/119+b'/120)$.
Legality gives $|a'-\rho b'|\le324$, so
$|a'-\alpha l|\le324/(1+\rho)$. The exponents increase by
$120\cdot79$ or $120\cdot80$ according to the next letter.
Subadditivity fills the bounded gaps.

The PQL property requires the stable commutator length seminorm to be
piecewise rational linear on every finite-dimensional rational subspace
\cite[Definitions~4.23 and~4.26]{scl}. The class of $g$ is rational
and nonzero by its positive stable length. On its span the PQL property
would force a rational value at $g$.

\subsection{The values forced by extremality}\label{sec:dual}

The comparison surfaces determine the seam values of \emph{every}
extremal quasimorphism, once its sign and defect are fixed. We give
the argument for both constructions.

\begin{proof}[Completion of the proof of Corollary~\ref{cor:quad}]
We first recall the existence argument used also in
Sections~\ref{sec:two} and~\ref{sec:acc}. For an element $y$ of
positive stable length in the derived group of any group $G$,
we seek a homogeneous $\Psi$ of defect one with
$\Psi(y)=2\scl(y)$. On the line through $y$ in
$\BH(G)$ take the functional with that value. Extend by Hahn--Banach
under $2\scl$, then linearly across a complement in real $1$-chains
modulo conjugacy and powers. Evaluation on elements is homogeneous
and conjugacy invariant. Since $x+x'-xx'$ bounds a pair of pants,
the chain surface formula \cite[Proposition~2.74]{scl} gives defect
at most one. The pants estimate on fillings of powers of $y$ forces
defect at least one. This is the extremal case of Bavard duality
\cite[Theorem~2.70]{scl}.

Take $y=g$ here and $y=z$ in Proposition~\ref{prop:criterion}.
In the first case put $U_1=U$, $U_2=V$, $k=(1,1)$ and
$\beta=(1/119,1/120)$. In the second put $\beta_i=b_i$ for $i>0$.
The leaf relations give $\Psi(U_i)\le\beta_i$ in both cases.
Indeed a homogeneous quasimorphism has absolute value at most its
defect on a commutator by conjugacy invariance, and a genus-$h_i$
leaf costs $2h_i-1$. On the other hand, applying the pants estimate
to $T_j$ and dividing by $\one u_j$ gives in the limit
\[
   \sum_i v_i\Psi(U_i)\ \ge\ (kv)\Psi(z)-1=\beta v .
\]
Here $u_j/(\one u_j)\to v$, and the equality uses $\Psi(z)=s_0$
in the quadratic case and $\Psi(z)=2s$ in the general case. Every
$v_i$ is positive, so $\Psi(U_i)=\beta_i$ for all $i$. In particular
the conclusions hold for any normalized extremal on the larger group
of Section~\ref{sec:two}, by restriction and preservation of length.

In both cases the leaf bounds are therefore sharp simultaneously.
On nonnegative real combinations of the indicated classes we have
\[
  2\scl_G\left(tz+\sum_i t_i U_i\right)
     =t\Psi(z)+\sum_i t_i\beta_i\qquad(t,t_i\ge0).
\]
All these classes are real boundaries. The lower bound follows from
$\Psi$ by the chain surface formula, the upper bound by subadditivity,
the leaf fillings and homogeneity.

In the quadratic group the defect inequality applied to $V=bz$
gives $\Psi(b)\le 1/120-s_0+1=-\alpha/14280<0$.
Thus $\Psi|_H$ differs from $Q$ of Lemma~\ref{lem:score}, since
$Q(b)>0$.
\end{proof}

\section{Scope and finite verification}\label{sec:scope}

Across torsion-free word-hyperbolic groups the spectrum on the
commutator subgroup contains the nonnegative real algebraic numbers
and is contained in the nonnegative right-computable reals. For the
second inclusion, enumerate proofs from a finite presentation that
$g^m$ is a product of $p$ commutators, in parallel for $m\ge1$ and
$p\ge0$. Enumerate all rationals strictly above any witnessed $p/m$.
The infimum formula shows that this gives exactly the strict rational
upper cut of $\scl_G(g)$.

In a presented hyperbolic group even the individual lengths
$\cl_G(g^m)$ are computable for $g\in[G,G]$. For successive
$p=0,1,\ldots$ decide the corresponding equation with constants by
Dahmani and Guirardel \cite[Theorem~1]{dg}. The first affirmative answer
gives the length. This alone does not give a rate of convergence.
Indeed, for a computable nonincreasing sequence of nonnegative rationals
$q_m$, the integers $a_m=\lceil m q_m\rceil$ are subadditive since
$q_{m+n}\le\min(q_m,q_n)$. Their limiting slope is $\lim q_m$, which
can be noncomputable. For example, at stage $m$ subtract from one the
weights $4^{-i}$ of the programs $i\ge1$ detected to halt so far in
a dovetailed enumeration. The tail after $i$ is at most $4^{-i}/3$,
so two-sided computation of the limit would decide halting successively.
This example concerns abstract sequences only.

It remains open here whether a transcendental value occurs in the
hyperbolic class or whether the upper inclusion is an equality.
Rationality for closed surface groups also remains open here.
For a null-homologous integral chain supported on a non-filling
multicurve in a closed orientable surface of genus at least two,
Forester and Malestein \cite[Theorem~1.1]{surface} prove rationality
and existence of an extremal surface.
The free-group case of Theorem~\ref{thm:acc} gives an accumulation
point at $3/4$. It does not establish that this is the first one, or
settle the spectrum questions in \cite[Problem~18.41]{kourovka}.
The accumulation theorem of Calegari and Fujiwara
\cite[Theorem~B]{gap} counts conjugacy classes with multiplicity.
Here the values approaching a limit are distinct.

The general bounds follow from the surface arguments above.
For the examples, \texttt{verify.py} checks the printed words,
incidence matrices, windows and signed cyclic overlaps, and uses
exact arithmetic for the projection and weight tests in degrees
two through six, including \eqref{eq:integer}. It checks the
quadratic covering calculation at depths $1$ through $64$ and
the cubic comparison estimates at depths $0$ through $64$ for
six choices of weights giving five targets. Only the quadratic
example and the cubic example with $N=65536$ are tested on
prefixes of lengths $1$ through $256$. For this last example
the $3993$ signed comparisons test a numerical inequality with
the weaker coefficient $1/27000$ in place of $1/2252$ on a finite
grid, without assuming that a surface realizes the data. For $3\le n\le128$
the script checks the rank-four words and the substitutions in
Calegari's formulas. It does not compute the minimum over surfaces.

\appendix
\section{\texorpdfstring{T\kern0.04emwo}{Two} thirteen-generator cubic examples}\label{sec:cubic}

We give the words explicitly so that one can check the overlap conditions
without the existence argument of Section~\ref{sec:search}. In the
following substitution on $a,b,c$, indented lines continue the same word.
\begingroup\small
\begin{verbatim}
a -> accbcbccababbccbccabcccacbcbcbacacbcacbacaacbbbccbccccababbcbcbaacacaacb
     acbcaacbcbcbbcabbbbbaaabbbacbcaccababbbacbacbccaaccabcccabcaaaccacbcabcb
     aacccbacabcbbbbcaacabbccaaaaabcccaccaccbcbbccbbcbcbccacbcbabbbccbbcacaab
     cacbcabcbcabccccbccaacbccaabcbbbcaccbbcbaccaabbbacbbcbccbcccbacca
b -> bcbcabcabbbbbcccccaaccbaccbbcbabbcacabbbcbcccbababcbcccbacbccbccabccabca
     baabbcbaaaaccaabcbccabbbccbbababbcabbcaacbacaccccbacabccbcbccbccaccacabb
     bbaaabbaacbbbbcccbccbacaacacbccccababbaacbbcacbbaccacacccccccaabccbaacac
     cabcccb
c -> cbccabcacbacacbccccbaccabccbcccbbccaaacbbabaccccbcccababcbacaabbbbbbbbcb
     cbaaaccaccaabacbcbcbacbaabbcbccabcbbcbccbabbacacbaaccbaacbccbccbbcbbaabb
     cccbbcacacaccbcbcaabcabcabcacaacc
\end{verbatim}
\endgroup
The lengths are $281,223,177$. Direct enumeration gives $648$ distinct
internal windows of length $12$. The $1380$ indexed cyclic shifts of the
relators and their inverses have distinct length-$12$ prefixes, and two
agree through length $11$. Thus the maximum overlap is $11$, with
$6\cdot11<180$.

Let $\rho=\sqrt[3]{2}$ and use the matrices
\[
  T=\begin{pmatrix}0&1&0\\0&0&1\\2&0&0\end{pmatrix},\qquad
  M=(I+T+T^2)^4
    =\begin{pmatrix}73&58&46\\92&73&58\\116&92&73\end{pmatrix}.
\]
The columns of $M$ count the displayed words. Set
\[
 P=\frac{I+T/\rho+T^2/\rho^2}{3},\qquad
 \mu=(1+\rho+\rho^2)^4,\qquad
 v=\frac{(1,\rho,\rho^2)\tr}{1+\rho+\rho^2}.
\]
Since $T^3=2I$, $TP=PT=\rho P$ and $P$ fixes $v$. In fact
$P_{ij}=\rho^{i-j}/3$, so $P$ has rank one. Reducing entries modulo
$\rho^3-2$ and using $1.259921<\rho<1.259922$ gives
$\norm{M-\mu P}_1<1/8$. Here $C=2252$. For the comparison surfaces,
$(I-M)(19,-13,-14)\tr=30e_1$ and
$30+19\cdot284+13\cdot226+14\cdot180=10884$. We may use $m_0=30$
and $p_0=5442$.

\subsection{A small value on a commutator}

Put $k=(N,N,N+1)$ and $h=(1,1,1)$. The identity
$(\rho-1)(1+\rho+\rho^2)=1$ gives $v_3=2-\rho^2<1/2$. Thus
\[
        s=\frac1{N+v_3},\qquad
        (h-sk)v=0,\qquad \norm{2h-2sk}_\infty
                           =\frac{2(1-v_3)}{N+v_3}.
\]
The test \eqref{eq:criterion} holds exactly when
$N\ge C(1-v_3)-v_3$, that is, $N\ge1323$ for integer $N$ by the
enclosure above. This is a threshold for the test alone.
For instance $N=65536$ gives $s=1/(65538-\sqrt[3]{4})$.
The three substitution relations together with
\[
 \begin{aligned}
     z&=[x_0,y_0],& a z^{65536}&=[x_1,y_1],\\
     b z^{65536}&=[x_2,y_2],& c z^{65537}&=[x_3,y_3]
 \end{aligned}
\]
give the full presentation. Proposition~\ref{prop:criterion} gives
$\scl_G(z)=s$ and $\cl_G(z)=1$. We have $(65538s-1)^3=4s^3$ and
$\rho=(65538-1/s)^2/2$, so $s$ generates the cubic field. The group
obtained by adjoining a rank-four free factor then has seventeen
generators in this presentation.

\subsection{Changing only the weights}

In the same $H$ take $s=\rho/4$ and $S=T/4$. A short specification
of the two rows is
\begin{equation}\label{eq:cubrows}
          w=\one M^3,\qquad k=4w,\qquad h=wT .
\end{equation}
The relation $Tv=\rho v$ gives the exact ratio. The integer test
below verifies the error bound, so \eqref{eq:compressed} applies
with $h_0=1$. The choice $w=\one M^6$ works as well, directly from
$\norm{S-sI}_1=(2+\rho)/4<1$ and
$2q\norm{S-sI}_1/8^6<1/32768$ for $q=4$. Both choices change only
the exponents in the presentation.

For a target smaller in modulus than its other conjugates, set
$s=63/50-\rho$, $q=50$ and $qS=63I-50T$. At $r=9$ the row
$h=\one M^9(63I-50T)$ is positive despite the negative entries of
$S$. The script verifies \eqref{eq:criterion} here and
also at $r=9$ for $3-\rho$ and $7/3$, both with $h_0=3$.

\subsection{\texorpdfstring{F\kern0.04emurther}{Further} degrees}

For $\rho=2^{1/d}$ take $T$ with superdiagonal ones, a two at the
lower left and zeros elsewhere. To prescribe $\rho/4$ take
$w=\one M^r$, $k=4w$ and $h=wT$. For each coordinate, the inequality
$C|h_i-\rho w_i|\le1$ in \eqref{eq:criterion} is equivalent to
\begin{equation}\label{eq:integer}
          (Ch_i-1)^d\le 2(Cw_i)^d\le (Ch_i+1)^d .
\end{equation}
All bases are positive. This avoids subtracting two large, nearly
equal numbers. Coefficients of $M$ are in increasing powers of $T$.
The cubic uses the printed words. The function \texttt{word\_data}
in the accompanying script specifies the other words by a deterministic
permutation of each interior.
\begin{center}
\begin{tabular}{clrrr}
\hline
$d$ & Coefficients of $M$ & $w_0$ & $r$ & Generators\\
\hline
2 & 256, 181 & 32 & 3 & 10 \\
3 & 73, 58, 46 & 12 & 3 & 13 \\
4 & 89, 75, 63, 53 & 20 & 5 & 16 \\
5 & 71, 62, 54, 47, 41 & 20 & 7 & 19 \\
6 & 843, 751, 669, 596, 531, 473 & 20 & 7 & 22 \\
\hline
\end{tabular}
\end{center}
Here $P_{ij}=\rho^{i-j}/d$ and $v_i=(\rho-1)\rho^{i-1}$. The
geometric sum gives $\one v=1$, and $\mu$ is the listed polynomial
evaluated at $\rho$. Reduction modulo $X^d-2$ and rational enclosures
verify the projection and contraction bounds. The table uses the
first positive $r$ passing \eqref{eq:integer} in all coordinates.
The more conservative choices $r=19,6,19,19,23$, respectively,
also work. These instances need not meet the auxiliary bound
\eqref{eq:uniform}. Eisenstein at two gives degree $d$ in each case.

\reserveheight{9\baselineskip}
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}
\small
\raggedright

\bibitem{blanchi}
L.~Blanchi, \href{https://hexagonmath.org/2612.07318v3}{\emph{Universal
groups for stable commutator length and simplicial volume}},
Hexagon 2612.07318, preprint, December 26, 2026.

\bibitem{blanchitwo}
L.~Blanchi, \href{https://hexagonmath.org/2612.09284v2}{\emph{Universal
groups, simplicial seminorms and bounded cohomology}},
Hexagon 2612.09284, preprint, December 27, 2026.

\bibitem{scl}
D.~Calegari, \href{https://math.uchicago.edu/~dannyc/books/scl/scl.pdf}{\emph{scl}},
MSJ Memoirs \textbf{20}, Mathematical Society of Japan, Tokyo, 2009.

\bibitem{free}
D.~Calegari, \doi{10.1090/S0894-0347-09-00634-1}{Stable commutator
length is rational in free groups}, J.~Amer. Math. Soc. \textbf{22}
(2009), no.~4, 941--961.

\bibitem{surgery}
D.~Calegari, \doi{10.1112/jtopol/jtr001}{Scl, sails, and surgery},
J.~Topol. \textbf{4} (2011), no.~2, 305--326.
For Proposition~4.5 and the subsequent $F_4$ identity see
\href{https://arxiv.org/abs/0907.3541v3}{arXiv:0907.3541},
November 23, 2010, pp.~17--18.

\bibitem{homology}
D.~Calegari, \doi{10.2140/gt.2008.12.1995}{Surface subgroups from
homology}, Geom. Topol. \textbf{12} (2008), no.~4, 1995--2007.

\bibitem{gap}
D.~Calegari and K.~Fujiwara, \doi{10.4171/GGD/75}{Stable commutator
length in word-hyperbolic groups}, Groups Geom. Dyn. \textbf{4}
(2010), no.~1, 59--90.

\bibitem{cw}
D.~Calegari and A.~Walker,
\href{https://nyjm.albany.edu/j/2011/17-31.html}{\emph{Isometric
endomorphisms of free groups}}, New York J. Math. \textbf{17}
(2011), 713--743.

\bibitem{fp}
L.~Chen, \doi{10.2140/agt.2018.18.3279}{Scl in free products},
Algebr. Geom. Topol. \textbf{18} (2018), no.~6, 3279--3313.

\bibitem{chen}
L.~Chen, \doi{10.1007/s00222-020-00951-0}{Scl in graphs of groups},
Invent. Math. \textbf{221} (2020), no.~2, 329--396.
Theorem numbering follows
\href{https://arxiv.org/abs/1904.08360v3}{arXiv:1904.08360},
November 5, 2026.

\bibitem{ch}
L.~Chen and N.~Heuer, \emph{Spectral gap of scl in graphs of groups
and $3$-manifolds}, \href{https://arxiv.org/abs/1910.14146v3}{arXiv:1910.14146},
September 10, 2024.

\bibitem{ci}
D.~F.~Cummins and S.~V.~Ivanov,
\doi{10.1215/ijm/1498032025}{Embedding of groups and quadratic equations
over groups}, Illinois J. Math. \textbf{60} (2016), no.~1, 99--115.

\bibitem{dg}
F.~Dahmani and V.~Guirardel,
\doi{10.1112/jtopol/jtq010}{Foliations for solving equations in groups:
free, virtually free, and hyperbolic groups},
J.~Topol. \textbf{3} (2010), no.~2, 343--404.

\bibitem{surface}
M.~Forester and J.~Malestein, \doi{10.1017/prm.2023.121}{On stable
commutator length of non-filling curves in surfaces},
Proc. Roy. Soc. Edinburgh Sect.~A \textbf{155} (2025), no.~3, 975--992.

\bibitem{ffl}
F.~Fournier-Facio and Y.~Lodha, \doi{10.1016/j.aim.2023.109162}{Second
bounded cohomology of groups acting on $1$-manifolds and applications to
spectrum problems}, Adv. Math. \textbf{428} (2023), 109162.

\bibitem{heuer}
N.~Heuer, \emph{The full spectrum of scl on recursively presented groups},
\href{https://arxiv.org/abs/1909.01309v1}{arXiv:1909.01309},
September 3, 2019.

\bibitem{hl}
N.~Heuer and C.~L\"oh, \doi{10.1007/s00222-020-00989-0}{The spectrum
of simplicial volume}, Invent. Math. \textbf{223} (2021), no.~1, 103--148.

\bibitem{km}
O.~Kharlampovich and A.~Myasnikov,
\doi{10.1090/S0002-9947-98-01773-5}{Hyperbolic groups and free constructions},
Trans. Amer. Math. Soc. \textbf{350} (1998), no.~2, 571--613.

\bibitem{khrulev}
O.~Khrulev, \doi{10.5281/zenodo.25669499}{Irrational stable commutator
length in a right-angled Artin group}, Zenodo, English preprint,
December 26, 2026.

\bibitem{kourovka}
E.~I.~Khukhro and V.~D.~Mazurov (eds.),
\href{https://kourovkanotebookorg.wordpress.com/wp-content/uploads/2026/12/21tkt-2.pdf\#page=131}{\emph{Unsolved
problems in group theory. The Kourovka Notebook}}, no.~21, Sobolev
Institute of Mathematics, Novosibirsk, 2026, Problem~18.40
(D.~Calegari), p.~131.

\bibitem{ls}
R.~C.~Lyndon and P.~E.~Schupp,
\doi{10.1007/978-3-642-61896-3}{Combinatorial group theory},
Classics in Mathematics, Springer, Berlin, 2001.

\bibitem{texas}
Texas Experimental Geometry Lab,
\href{https://sites.utexas.edu/geometry-lab/2024/11/28/our-work/}{\emph{Stable
commutator length: Our work}}, University of Texas at Austin,
November 28, 2024, first slide under \emph{Previously Known Results}.

\bibitem{zhuang}
D.~Zhuang, \doi{10.3934/jmd.2008.2.499}{Irrational stable commutator
length in finitely presented groups}, J.~Mod. Dyn. \textbf{2} (2008),
no.~3, 499--507.
\end{thebibliography}
\end{document}